\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array,booktabs,longtable}
\usepackage{xcolor}
\usepackage[hyphens]{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\notlean}{supplementary}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\DeclareRobustCommand{\casboundname}{\texttt{casBound\_holds}}

\newtheorem{proposition}{Proposition}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem*{example}{Running example \textup{(\notlean)}}
\newtheorem*{observation}{Observation \textup{(\notlean)}}
\theoremstyle{remark}
\newtheorem*{remarks}{Remarks \textup{(\notlean)}}

\newcommand{\aboutnotice}{%
  \par\addvspace{1em}%
  \begingroup\setlength{\fboxsep}{9pt}%
  \noindent\fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
    \small
    \textbf{About this document}\par\smallskip
    An automated process generated all of this document, including this
    notice. It combined mechanical work (a Lean build, dependency extraction
    and scripted checks) with AI work (OpenAI models through Codex and
    Anthropic Claude models). No human wrote, edited or checked the text
    of version 1. An AI model drafted version 2 after the AI review of
    version 1 (Section~\ref{sec:process}). No human checked version 2
    either.

    \smallskip
    Louis P. Slothouber, a computer scientist, set the goal of building a tool
    to explain AI-generated Lean proofs, approved the plan and method choices
    proposed by the AI agents and decided to publish. Louis P. Slothouber
    decided to revise version 1 after the review.
    Report errors at \url{https://github.com/lpkralv/alpoge-lean-expositions}.
  \end{minipage}}%
  \par\endgroup
}
\makeatletter
\let\amssetabstract\@setabstract
\renewcommand{\@setabstract}{\aboutnotice\amssetabstract}
\makeatother

\title[The tableau Casimir bound in Alp\"oge's Lean archive]{An automatically generated exposition of the Casimir bound
\texorpdfstring{\casboundname}{casBound\_holds}
in Alp\"oge's Lean proof of the Riemann hypothesis}
\author{Louis P. Slothouber}
\thanks{ORCID \href{https://orcid.org/0009-0005-4535-3306}{0009-0005-4535-3306}. Email \href{mailto:lpslot@me.com}{lpslot@me.com}}
\date{Version 2. Version 1 appeared as Zenodo \href{https://doi.org/10.5281/zenodo.24514672}{10.5281/zenodo.24514672} and Hexagon \href{https://hexagonmath.org/2611.01006v1}{2611.01006v1}.}
\hypersetup{
  pdftitle={An automatically generated exposition of the Casimir bound casBound\_holds in Alp\"oge's Lean proof of the Riemann hypothesis},
  pdfauthor={Louis P. Slothouber}
}

\begin{document}

\begin{abstract}
Take a finite set of boxes arranged in columns and a tensor \(f\) in a tensor
power of \(\mathbb C^n\), one factor per box, that changes sign when two boxes
of one column are exchanged. Let \(K\) be the quadratic Casimir operator of
\(\mathfrak{gl}_n\) acting on the factors in a union of whole columns, of
heights \(h_c\le n\). Then
\[
\operatorname{Re}\langle f,Kf\rangle\le
\Bigl(\sum_{c}h_c(n+1-h_c)+2\sum_{\{c,c'\}}\min(h_c,h_{c'})\Bigr)\|f\|^2 .
\]
The coefficient is the Casimir eigenvalue on the Cartan component, the
summand generated by the product of highest-weight vectors. The Lean theorem
\texttt{casBound\_holds} gives the equivalent bound by tableau labels and
proves it with matrix units, swaps and counting. If \(f\) alternates on
\(s\) boxes and \(Y\) sums the swaps of an outside box with those boxes, then
\(\|f\|^2-\operatorname{Re}\langle f,Yf\rangle=\|f-Yf\|^2/(s+1)\).
Summing this identity over column pairs gives the deficit in the bound.
In the archive, a scalar shift brings the bound to the required automorphic
Casimir scalar.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The coordinate proof in outline}

Fix an integer \(n\ge0\) and a finite set of boxes arranged in columns. Attach
a copy of \(\mathbb C^n\) to every box, and let \(f\) be a tensor in the
product of these copies that changes sign whenever two boxes of the same
column are exchanged. Select a union \(S\) of whole columns, write \(h_c\le n\)
for the height of the selected column \(c\), and let \(K\) be the quadratic
Casimir operator of \(\mathfrak{gl}_n\) acting on the factors in \(S\).
The bound is
\begin{equation}\label{eq:heights}
\operatorname{Re}\langle f,Kf\rangle\le
\Bigl(\sum_{c}h_c(n+1-h_c)+2\sum_{\{c,c'\}}\min(h_c,h_{c'})\Bigr)\|f\|^2 ,
\end{equation}
where the first sum runs over the selected columns and the second over
unordered pairs of distinct selected columns.

The box labels used in Lean can be assigned independently of \(f\) and
\(K\). A column of height \(h\) carries labels \(n-h,\ldots,n-1\), so two
columns have one common label for every box in the shorter column.
Section~\ref{sec:proofB} derives \eqref{eq:heights} from the labelled statement.

The coefficient is the largest Casimir eigenvalue in the product of the
column exterior powers. It occurs on the Cartan component, the irreducible
summand generated by the tensor of highest-weight vectors
\cite[\S 1, p.~309]{Baur}. Section~\ref{sec:hw} computes the eigenvalue.

Alp\"oge's Lean archive states the bound by labels on the boxes
(Theorem~\ref{thm:A}), under the name \lean{CasBound}, and proves it as
\casboundname\ using matrix units, swaps and counting. In its application,
the archive subtracts a scalar from each diagonal generator of the tensor
action. This shift brings the bound on the coefficient representation's
Casimir to the automorphic Casimir scalar. Any excess in the bound survives
the shift (Section~\ref{sec:role}).

Let \(f\) alternate on a set \(B\) of \(s\) boxes, let \(p\) be a box outside
\(B\), and let \(Y\) be the sum of the swaps of \(p\) with the boxes of \(B\).
Then
\begin{equation}\label{eq:onebox}
\|f\|^2-\operatorname{Re}\langle f,Yf\rangle=\frac{\|f-Yf\|^2}{s+1}\ge0 .
\end{equation}
So the swaps from one box into an alternating column contribute at most
\(\|f\|^2\) in total, however tall the column, although a single one of them
can contribute a positive amount. The Casimir is \(n\) times the number of
selected boxes times the identity, plus the swaps over ordered pairs of
distinct selected boxes. A swap inside a column contributes \(-\|f\|^2\). For two
columns, apply \eqref{eq:onebox} to each box of the shorter one. This bounds
the swaps between the two columns by \(\min(h_c,h_{c'})\|f\|^2\) in each of the
two orders. Adding up gives \eqref{eq:heights}. In Theorem~\ref{thm:B} (\notlean),
the difference between the right and left sides of \eqref{eq:heights}
is a sum of squared norms \(\|f-Y_pf\|^2\) with positive weights.

\subsection{The archive and its formal status}

On 20 November 2026 Levent Alp\"oge released a Lean archive covering the
Riemann hypothesis and its generalization to Dirichlet \(L\)-functions
\cite{JointStatement,AlpogeArchive}. The remark that
accompanies it describes the work as joint with an AI model: ``I believe I
have, working with Claude, discovered a proof of the Riemann Hypothesis'', and
``Claude and I have also formalized the arguments without assumptions.'' \cite{AlpogeRemark}. Below,
``the archive's proof'' means the proof in that archive, with the authorship its
remark describes.

In \emph{Lean verification of the Riemann Hypothesis} (Lean community blog,
21 November 2026), the Lean FRO and the Mathlib Initiative certified the
correctness of the formal statement and proof of Mathlib's
\lean{RiemannHypothesis} \cite{JointStatement}. That certification concerns
ordinary RH. The proof term for \lean{riemannHypothesis} in \lean{Main.lean}
depends on \casboundname\ through the archive's proof of
\lean{EveryCharacter}. Table~\ref{tab:application} gives the chain of
declarations.

The theorem has one caller in the archive,
\lean{ClozelCohomologicalOfThree.\allowbreak{}lean}, which uses it in the
representation-theoretic input to the Weil-bound part of the proof
(Section~\ref{sec:role}). Its import closure outside Mathlib consists of ten
files with 975 lines. Of these, 466 lines are the five files that prove the
bound, and the rest are definitions and other declarations brought in by
imports. The ten files contain no \lean{sorry}, \lean{admit} or \lean{axiom}. In the
review of version 1 (Section~\ref{sec:process}), two AI reviewers each
recompiled the ten files with Lean 4.33.1, one of them against Mathlib
revision \lean{0df444a3}, and ran \lean{\#print axioms} on \casboundname. Both
reported the three axioms \lean{propext}, \lean{Classical.\allowbreak{}choice} and
\lean{Quot.\allowbreak{}sound}.

An AI-run coverage survey on 24 November 2026 compared 38 proved theorems on
the archive's route to \lean{Main.\allowbreak{}lean} with nine write-ups of the proof
\cite{Rodgers,Zhang,Slijepcevic,Jaswal,Rubinstein,Dupuy,Park,Adriazola,Ulam}.
It found explanations for 25 theorems and outlines for 11. A search of the
text of Rodgers's version 2 for \lean{casBound} found no match. None of the nine copies examined explains the tableau Casimir bound.

\subsection{Reading the Lean references}\label{sec:marks}

Theorem~\ref{thm:A} and Propositions~\ref{prop:1}--\ref{prop:9} state
results from the Lean archive. Their proofs follow the Lean proofs.
Section~\ref{sec:concordance} gives the declarations and line numbers.

\emph{Supplementary} marks arguments and illustrations supplied by the
exposition. Section~\ref{sec:limitations} lists them and records the AI
checks.

\section{Setting and statement}\label{sec:statement}

\subsection{Boxes, columns and labels}\label{sec:boxes}

Throughout, \(n\ge0\) is the dimension of the defining space, and \(L_n=\{0,\ldots,n-1\}\),
which is empty for \(n=0\). The combinatorial data are a finite set \(Q\),
whose elements are called boxes or slots, a set \(C\) of column indices, a map
\(\gamma:Q\to C\) giving the column of each box, a map \(b:Q\to L_n\) giving
its label, and a set \(S\subseteq Q\) of selected boxes. The set \(C\) may be
infinite; all sums below are finite. The box labels \(b\) are fixed. A tensor
coordinate assignment \(x\) specifies a basis index at each box. We write
\[
\begin{aligned}
d&=|S|,& S_c&=\{p\in S:\gamma(p)=c\},& h_c&=|S_c|,\\
C_S&=\gamma(S),& m_i&=|\{p\in S:b(p)=i\}| .
\end{aligned}
\]
So \(h_c\) is the height of the selected column \(c\), the set \(C_S\)
consists of the columns that meet \(S\), called the active columns, and
\(m_i\) is the multiplicity of the label \(i\) among the selected boxes. Two
conditions on these data are used.
\begin{itemize}
\item The \emph{tableau condition} \(\mathcal T(\gamma,b)\). Distinctness: two
  boxes in the same column with the same label coincide. Upward closure: for
  every \(p\in Q\) and \(i\in L_n\) with \(b(p)<i\) there is \(q\in Q\) with
  \(\gamma(q)=\gamma(p)\) and \(b(q)=i\).
\item \emph{Whole-column selection} \(\mathcal U(\gamma,S)\). For all
  \(p,q\in Q\) with \(\gamma(p)=\gamma(q)\), the box \(p\) is in \(S\) if and
  only if \(q\) is.
\end{itemize}

\begin{observation}
Assume \(\mathcal T(\gamma,b)\) and \(\mathcal U(\gamma,S)\). Then for every
active column \(c\) the labels of the boxes in \(S_c\) are exactly
\(n-h_c,\ldots,n-1\), each carried by one box. In particular \(h_c\le n\), two
active columns \(c\ne c'\) have exactly \(\min(h_c,h_{c'})\) labels in common,
and \(m_i\) is the number of active columns of height at least \(n-i\).
\end{observation}

\begin{proof}
Let \(\ell_c\) be the least label in \(S_c\). Distinctness makes \(b\)
injective on \(S_c\). Upward closure gives, for each \(i\) with
\(\ell_c<i\le n-1\), a box of column \(c\) with label \(i\), and whole-column
selection puts that box in \(S\). So the labels of \(S_c\) are exactly
\(\ell_c,\ldots,n-1\) and \(h_c=n-\ell_c\). The other claims follow, since the
label \(i\) occurs in \(S_c\) exactly when \(n-h_c\le i\).
\end{proof}

Propositions~\ref{prop:4} and~\ref{prop:7} use distinctness, upward closure
and whole-column selection directly. By the Observation, the data on \(S\)
can also be read by heights. Read the \(m_i\) from \(i=n-1\) downward to
obtain the partition conjugate to the sorted heights
(\notlean) \cite[ch.~I, \S 1, (1.3)]{Macdonald}.

\begin{figure}[ht]
\centering
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{r@{\quad}|c|c|c|c|@{\quad}l}
\multicolumn{1}{r@{\quad}}{label} & \multicolumn{1}{c}{\(c_1\)} & \multicolumn{1}{c}{\(c_2\)} & \multicolumn{1}{c}{\(c_3\)} & \multicolumn{1}{c@{\quad}}{\(c_4\)} & multiplicity \\
\multicolumn{1}{r@{\quad}}{\(0\)} & \multicolumn{1}{c}{} & \multicolumn{1}{c}{} & \multicolumn{1}{c}{} & \multicolumn{1}{c@{\quad}}{} & \(m_0=0\) \\
\cline{2-2}
\(1\) & \(1\) & \multicolumn{1}{c}{} & \multicolumn{1}{c}{} & \multicolumn{1}{c@{\quad}}{} & \(m_1=1\) \\
\cline{2-4}
\(2\) & \(2\) & \(2\) & \(2\) & \multicolumn{1}{c@{\quad}}{} & \(m_2=3\) \\
\cline{2-5}
\(3\) & \(3\) & \(3\) & \(3\) & \(3\) & \(m_3=4\) \\
\cline{2-5}
\multicolumn{1}{r@{\quad}}{height} & \multicolumn{1}{c}{\(3\)} & \multicolumn{1}{c}{\(2\)} & \multicolumn{1}{c}{\(2\)} & \multicolumn{1}{c@{\quad}}{\(1\)} & \\
\end{tabular}
\caption{Four selected columns at rank \(n=4\), with heights \(3,2,2,1\). Each
box shows its label. A column of height \(h\) carries the labels
\(n-h,\ldots,n-1\), so the columns are aligned at the label \(n-1\), and
\(m_i\) is the number of boxes in the row of label \(i\). Reading upward,
the rows have lengths \(4,3,1\), with row index \(j=n-i\). Columns
\(c_1,c_4\) share the label \(3\), giving one match in each order. Here the
coefficient of Theorem~\ref{thm:A} is \(0+0+12+28=40\) by labels, and
\((6+6+6+4)+2\cdot 9=40\) by heights as in Theorem~\ref{thm:B}. This illustration is \notlean.}
\label{fig:columns}
\end{figure}

\subsection{Tensors, swaps and the Casimir}\label{sec:operators}

Let \(L_n^Q\) be the set of assignments \(x:Q\to L_n\), and let
\(\mathcal V=\mathbb C^{L_n^Q}\) be the space of complex functions on it. This
is the tensor power of \(\mathbb C^n\) with one factor for each box, written
in coordinates. The assignment \(x\) varies and the label map \(b\) stays
fixed. The inner product is
\(\langle f,g\rangle=\sum_{x}\overline{f(x)}\,g(x)\), conjugate-linear in the
first argument, with norm \(\|f\|\).

For \(p,q\in Q\) the \emph{swap} \(P_{pq}\) is defined by
\((P_{pq}f)(x)=f(x\circ(p\,q))\), where \((p\,q)\) is the transposition of the
two slots, and \(P_{pp}=\mathrm{Id}\). Each swap permutes the coordinate
basis, so it is a unitary involution and hence self-adjoint, and
\(P_{pq}=P_{qp}\). For two columns \(c\ne c'\) we write
\(X_{cc'}=\sum_{p\in S_c}\sum_{q\in S_{c'}}P_{pq}\) for the sum of the swaps
between them.

For \(i,i'\in L_n\) the \emph{matrix unit in slot \(p\)} is
\[
\bigl(E^{(p)}_{ii'}f\bigr)(x)=
\begin{cases}
f(x[p\leftarrow i']),&x(p)=i,\\
0,&x(p)\ne i,
\end{cases}
\]
where \(x[p\leftarrow i']\) is the assignment obtained from \(x\) by replacing
its value at \(p\) by \(i'\). It sends the basis vector \(e_{i'}\) to \(e_i\)
in slot \(p\) and is the identity in the other slots. The matrix units of
\(\mathfrak{gl}_n\) act on the factors in \(S\) by
\(G_{ii'}=\sum_{p\in S}E^{(p)}_{ii'}\), and the Casimir is
\[
K=\sum_{i,i'\in L_n}G_{ii'}G_{i'i}.
\]
This is the quadratic Casimir of \(\mathfrak{gl}_n\) for the trace form, with
the scalar direction included (\notlean) \cite[Example~5.4]{Yang}. If \(\mathcal V'\) is the tensor space of the unselected slots, then
\(K=K_S\otimes I_{\mathcal V'}\), where \(K_S\) acts on the selected slots.
The Lean statement uses the coefficient module \(\mathbb C\) and sets its
term in each generator to zero.

\subsection{The theorem}

\begin{maintheorem}[Tableau Casimir bound; in the Lean as \casboundname]\label{thm:A}
\[
\begin{gathered}
\text{For every }n\in\mathbb Z_{\ge0},\ \text{finite set }Q,\ \text{set }C,\
\gamma:Q\to C,\ b:Q\to L_n,\ S\subseteq Q,\ f\in\mathcal V,\ \text{assume}\\
\forall p,q\in Q,\quad
  \gamma(p)=\gamma(q)\ \land\ b(p)=b(q)\ \Longrightarrow\ p=q,\\
\forall p\in Q,\ \forall i\in L_n,\quad
  b(p)<i\ \Longrightarrow\ \exists q\in Q:\ \gamma(q)=\gamma(p),\ b(q)=i,\\
\forall p,q\in Q,\quad
  \gamma(p)=\gamma(q)\ \Longrightarrow\ (p\in S\ \Longleftrightarrow\ q\in S),\\
\forall p,q\in Q,\quad
  \gamma(p)=\gamma(q)\ \land\ p\ne q\ \Longrightarrow\ P_{pq}f=-f.
\\[3pt]
\text{Then}\qquad
\operatorname{Re}\langle f,Kf\rangle
\le \left(\sum_{i\in L_n}m_i(m_i+2i+1-n)\right)\|f\|^2 .
\end{gathered}
\]
\end{maintheorem}

The first two hypotheses are the tableau condition \(\mathcal T(\gamma,b)\),
the third is whole-column selection \(\mathcal U(\gamma,S)\), and the fourth
says that \(f\) alternates within every column. This is the statement of the
Lean theorem, written in the notation above. The following comments are
supplementary.
\begin{itemize}
\item The operator \(K\) is self-adjoint, because the adjoint of \(G_{ii'}\)
  is \(G_{i'i}\). So \(\langle f,Kf\rangle\) is real, and the real part is
  there to match the Lean statement.
\item The hypotheses are stated on all of \(Q\). The proof uses the tableau
  condition and the alternation only for boxes of \(S\).
\item For \(n=0\) the label map forces \(Q=\varnothing\). If \(S=\varnothing\) or \(f=0\), both sides are
  zero.
\end{itemize}

\subsection{The form by heights, and the bound as a sum of squares}

\begin{maintheorem}[Heights form and sum of squares; \notlean]\label{thm:B}
Assume the hypotheses of Theorem~\ref{thm:A}.
\begin{itemize}
\item[(a)] The coefficient can be written by heights:
\[
\sum_{i\in L_n}m_i(m_i+2i+1-n)
=\sum_{c\in C_S}h_c(n+1-h_c)+2\sum_{\{c,c'\}\subseteq C_S}\min(h_c,h_{c'}),
\]
where the second sum is over two-element subsets.
\item[(b)] For each two-element subset \(\{c,c'\}\) of \(C_S\) name the two
columns so that \(h_c\le h_{c'}\), with either naming in a tie, and for
\(p\in S_c\) put \(Y_p=\sum_{q\in S_{c'}}P_{pq}\) for that pair. Then
\[
\Bigl(\sum_{i\in L_n}m_i(m_i+2i+1-n)\Bigr)\|f\|^2-\operatorname{Re}\langle f,Kf\rangle
=2\sum_{\{c,c'\}\subseteq C_S}\ \frac{1}{h_{c'}+1}\sum_{p\in S_c}\|f-Y_pf\|^2 .
\]
\item[(c)] Equality holds in Theorem~\ref{thm:A} exactly when \(Y_pf=f\) for
every such pair and every \(p\in S_c\).
\end{itemize}
\end{maintheorem}

In part (a), a column of height \(h\) contributes \(nh\) from the diagonal
part of \(K\) and \(-h(h-1)\) from the swaps inside it, and an unordered pair
of columns contributes at most twice the smaller height. Part (b) writes
the deficit as a sum of squares. Each vector \((f-Y_pf)/(h_{c'}+1)\) is the
antisymmetrization of \(f\) over the taller column together with one box
\(p\) of the shorter one (Section~\ref{sec:onebox}). The Lean proves the
inequality of Theorem~\ref{thm:A} and counts by labels throughout; heights
do not appear in it. Theorem~\ref{thm:B} is proved in
Section~\ref{sec:proofB} from the steps of the Lean proof.

\begin{example}
Take \(n=2\) and three boxes, all selected: \(p_1,p_2\) form a column with
labels \(0,1\), and \(p_3\) is a column by itself with label \(1\). The
heights are \(2\) and \(1\), and \(m_0=1\), \(m_1=2\). The coefficient is
\(1\cdot 0+2\cdot 3=6\) by labels and \(2+2+2\cdot 1=6\) by heights. Write
\(\lvert x_1x_2x_3\rangle\) for the coordinate basis tensor at the assignment
\(p_j\mapsto x_j\), and take
\[
f=\frac{\lvert010\rangle-\lvert100\rangle}{\sqrt2},
\]
which alternates in \(p_1,p_2\) and has norm \(1\). At dimension two,
every tensor alternating in \(p_1,p_2\) attains the bound, since
\(\bigwedge^3\mathbb C^2=0\) makes the enlarged antisymmetrization vanish.

Keep the two columns and take \(n=3\). The labels are now \(1,2\) in the
first column and \(2\) in the second. Take the unit alternating tensor
\[
u=\frac{\lvert012\rangle+\lvert120\rangle+\lvert201\rangle
-\lvert021\rangle-\lvert102\rangle-\lvert210\rangle}{\sqrt6}.
\]
Every swap sends \(u\) to \(-u\). By Proposition~\ref{prop:2}, the
Casimir expectation is \(3\cdot3+2(-1-1-1)=3\). The height coefficient
is \(2(4-2)+1(4-1)+2\cdot1=9\), also \(1\cdot1+2\cdot4=9\) by labels.
For \(p_3\), the only box in the shorter column, \(Y_{p_3}u=-2u\).
The one-order deficit is \(\|u-Y_{p_3}u\|^2/(2+1)=9/3=3\).
Theorem~\ref{thm:B}(b) counts both orders, giving the deficit \(2\cdot3=6=9-3\).
\end{example}

\section{The coordinate proof}\label{sec:proof}

First expand the Casimir into swaps. Within-column swaps give exactly
\(-\|f\|^2\) per ordered pair. To bound cross-column swaps, sum the
one-box estimate from the shorter column, counting one match per common
label. The final step collects the diagonal, within-column and
cross-column terms by label.

\subsection{Expanding the Casimir}

\begin{proposition}[Contraction of two slot matrix units; Lean: \lean{pair\_\allowbreak{}apply}]\label{prop:1}
\[
\begin{gathered}
\text{For every }n\in\mathbb Z_{\ge0},\ \text{finite set }Q,\
p,q\in Q,\ f\in\mathcal V,\ x\in L_n^Q,\\
\sum_{i,i'\in L_n}\bigl(E^{(p)}_{ii'}E^{(q)}_{i'i}f\bigr)(x)
=
\begin{cases}
n f(x),&p=q,\\
f(x\circ(p\,q)),&p\ne q .
\end{cases}
\end{gathered}
\]
\end{proposition}

\begin{proof}
By the definition of the matrix units, the outer operator forces \(i=x(p)\)
and reads the intermediate assignment \(x[p\leftarrow i']\). The inner
operator contributes only when that intermediate assignment has value \(i'\)
at \(q\), and then replaces the value at \(q\) by \(i\).

When \(p=q\) the first replacement makes the inner condition automatic for
all \(n\) values of \(i'\), and the second restores \(i=x(p)\), giving
\(n f(x)\). When \(p\ne q\) the first replacement leaves \(x(q)\) intact, so
the inner condition forces \(i'=x(q)\) and exactly one term survives, also
when \(x(p)=x(q)\). Its replacements put the original value of each of the
two slots in the other and change nothing elsewhere.
\end{proof}

\begin{proposition}[Slot expansion of the Casimir; Lean: \lean{cas\_\allowbreak{}expand'}]\label{prop:2}
\[
\begin{gathered}
\text{For every }n\in\mathbb Z_{\ge0},\ \text{finite set }Q,\ S\subseteq Q,\\
K=nd\,\mathrm{Id}+
\sum_{p\in S}\ \sum_{\substack{q\in S\\q\ne p}}P_{pq}.
\end{gathered}
\]
\end{proposition}

\begin{proof}
Distribute the two sums over \(S\) in each product \(G_{ii'}G_{i'i}\) and
group the contraction over \(i,i'\) by the ordered pair of slots \((p,q)\).
Proposition~\ref{prop:1} gives \(n\,\mathrm{Id}\) for each of the \(d\) pairs
with \(p=q\) and \(P_{pq}\) for each of the \(d(d-1)\) pairs with \(p\ne q\).
\end{proof}

Each unordered pair of selected boxes contributes its swap twice. In the
two-dimensional example, \(K=6\,\mathrm{Id}+2(P_{p_1p_2}+P_{p_1p_3}+P_{p_2p_3})\).

\begin{remarks}
The expansion sets the coefficient-module term to zero. In the
application a scalar shift contributes mixed and quadratic terms, which
are computed separately in Section~\ref{sec:role}.

In the last display of the proof of Proposition~2.2, L\'evy sums over
ordered pairs of distinct slots. His Laplacian has the opposite sign to
the Casimir used here \cite[proof of Proposition~2.2, p.~6 of the preprint]{Levy}.
\end{remarks}

\subsection{One box against an alternating set}\label{sec:onebox}

Let \(B\subseteq Q\) have \(s\) elements, let \(p\in Q\setminus B\), and put
\(Y=\sum_{q\in B}P_{pq}\). Suppose \(f\) alternates on \(B\), that is,
\(P_{qq'}f=-f\) for distinct \(q,q'\in B\). Orthogonal projection onto tensors alternating on the enlarged set
gives the squared norm in \eqref{eq:onebox} (\notlean).

Let \(A\) be the orthogonal projector onto the tensors that alternate on the
enlarged set \(B\cup\{p\}\). It is the signed average of the slot
permutations of \(B\cup\{p\}\). Those \((s+1)!\) permutations fall into
\(s+1\) cosets of the subgroup permuting \(B\), represented by the identity
and the \(s\) transpositions \((p\,q)\) with \(q\in B\), which have sign
\(-1\). Because \(f\) already alternates on \(B\), each coset contributes one
term, and
\[
Af=\frac{f-Yf}{s+1}.
\]
For an orthogonal projector, \(\langle f,Af\rangle=\|Af\|^2\ge0\). Written
out, this is \eqref{eq:onebox}:
\(\|f\|^2-\operatorname{Re}\langle f,Yf\rangle=\|f-Yf\|^2/(s+1)\). So the
defect \(f-Yf\) is, up to the factor \(s+1\), the part of \(f\) that
alternates on the column together with the new box, and the divisor \(s+1\)
is the number of cosets. In the theory of the symmetric group this is the
one-column case of the factorization of Young projectors
\cite[(3)]{Jucys} and of the branching formula for them
\cite[\S 2, (7)--(9)]{Molev}.

Proposition~\ref{prop:3} states the inequality. Its Lean proof obtains the
identity \eqref{eq:onebox} as an intermediate calculation by multiplying
swaps (\lean{ReSwapSumLe.lean}, lines 65--68 and 80--81).

\begin{proposition}[Swaps from one outside box into an alternating set; Lean: \lean{re\_\allowbreak{}swapSum\_\allowbreak{}le'}]\label{prop:3}
\[
\begin{gathered}
\text{For every }n\in\mathbb Z_{\ge0},\ \text{finite set }Q,\
B\subseteq Q,\ p\in Q\setminus B,\ f\in\mathcal V,\\
\left(\forall q,q'\in B,\quad q\ne q'\ \Longrightarrow\ P_{qq'}f=-f\right)
\ \Longrightarrow\
\sum_{q\in B}\operatorname{Re}\langle f,P_{pq}f\rangle\le\|f\|^2.
\end{gathered}
\]
\end{proposition}

\begin{proof}
Set \(s=|B|\), \(Y=\sum_{q\in B}P_{pq}\) and \(g=f-Yf\). For distinct
\(q,q'\in B\) the three slots \(p,q,q'\) are distinct, because \(p\notin B\),
and the transposition relation on three distinct slots gives
\(P_{pq}P_{pq'}=P_{pq'}P_{qq'}\). This places the swap inside \(B\) next to
\(f\), so \(P_{pq}P_{pq'}f=-P_{pq'}f\). Also \(P_{pq}P_{pq}f=f\). Hence, for
each \(q\in B\),
\[
P_{pq}(Yf)=f-\sum_{q'\in B,\ q'\ne q}P_{pq'}f=f-Yf+P_{pq}f .
\]
Subtracting this equality from \(P_{pq}f\) gives \(P_{pq}g=-g\), so \(g\)
alternates on the enlarged set, as in the projector calculation.
Summing over \(q\in B\), the \(s\) diagonal products give \(sf\), and each
\(q'\) appears \(s-1\) times in the off-diagonal part, so
\[
Y^2 f=sf-(s-1)Yf .
\]
It follows that \(Yg=Yf-Y^2f=-s(f-Yf)=-sg\). Each term of \(Y\) is a
self-adjoint involution, so \(Y\) is self-adjoint and
\[
\begin{aligned}
\|g\|^2
 &=\operatorname{Re}\langle(\mathrm{Id}-Y)f,g\rangle
  =\operatorname{Re}\langle f,(\mathrm{Id}-Y)g\rangle
  =(s+1)\operatorname{Re}\langle f,g\rangle,\\
\|f\|^2-\sum_{q\in B}\operatorname{Re}\langle f,P_{pq}f\rangle
 &=\frac{\|f-Yf\|^2}{s+1}\ge0 .
\end{aligned}
\]
The division is valid for every \(s\ge0\). At \(s=0\) the sum is empty,
\(g=f\) and the divisor is \(1\).
\end{proof}

The proposition uses alternation only on the target set \(B\), and \(B\) can
be any set not containing \(p\). In the proof of Theorem~\ref{thm:A} it is
applied with \(B=S_c\) for a column \(c\) other than the column of \(p\). In
the two-dimensional example take \(p=p_3\) and \(B=\{p_1,p_2\}\). The swap
\(P_{p_1p_3}\) fixes \(\lvert010\rangle\) and sends \(\lvert100\rangle\) to
\(\lvert001\rangle\), and \(P_{p_2p_3}\) fixes \(\lvert100\rangle\) and sends
\(\lvert010\rangle\) to \(\lvert001\rangle\). So each of the two swaps has
expectation \(\operatorname{Re}\langle f,P f\rangle=1/2\), their sum is
\(1=\|f\|^2\), and \(Yf=f\): the example is an equality case.

\begin{remarks}
By the displayed identity, equality holds in
Proposition~\ref{prop:3} exactly when \(Yf=f\). At the other extreme, on a
tensor that alternates on all of \(B\cup\{p\}\) one has \(Yf=-sf\) and
\(g=(s+1)f\).

The operator \(Y\) commutes with every swap
inside \(B\), so it preserves the space of tensors alternating on \(B\). On
that space the identity \(Y^2=s-(s-1)Y\) factors as
\((Y-\mathrm{Id})(Y+s\,\mathrm{Id})=0\), so \(Y\) is self-adjoint with
spectrum in \(\{1,-s\}\). For \(s=0\), \(Y=0\), so the polynomial relation
and the spectral inclusion still hold. This gives \(Y\le\mathrm{Id}\)
for all \(s\). Equivalently,
\((\mathrm{Id}-Y)^2f=(s+1)(\mathrm{Id}-Y)f\).

On tensors alternating on all of \(B\cup\{p\}\), \(Yf=-sf\).
For \(s>1\) and \(f\ne0\), the norm \(s\|f\|\) exceeds \(\|f\|\),
while the quadratic form is \(-s\|f\|^2\).

\end{remarks}

\subsection{Counting labels in one column and across columns}

Write \(N=\|f\|^2\). The diagonal contributes \(nN\) per selected box.
Counting both orders at the lower label gives the within-column term
\(-2(n-1-i)N\) at a box of label \(i\). The cross-column estimate counts
one match for each of the \(m_i-1\) other boxes of that label, after the
swaps have been grouped by column pair.

\begin{proposition}[The number of higher labels in a selected column; Lean: \lean{count\_\allowbreak{}up}]\label{prop:4}
\[
\begin{gathered}
\text{For every }n\in\mathbb Z_{\ge0},\ \text{finite set }Q,\ \text{set }C,\
\gamma:Q\to C,\ b:Q\to L_n,\ S\subseteq Q,\ p\in S,\\
\mathcal T(\gamma,b)\ \land\ \mathcal U(\gamma,S)
\ \Longrightarrow\
|\{q\in S:\gamma(q)=\gamma(p),\ b(q)>b(p)\}|=n-1-b(p).
\end{gathered}
\]
\end{proposition}

\begin{proof}
Map each selected box in the column of \(p\) whose label exceeds \(b(p)\) to
its label. The map is injective by distinctness. Upward closure supplies a
box of that column for every label in \(L_n\) above \(b(p)\), and
whole-column selection puts each such box in \(S\). The map is therefore a
bijection onto the \(n-1-b(p)\) labels \(b(p)+1,\ldots,n-1\).
\end{proof}

\begin{remarks}
Injectivity alone gives only an upper bound for this count. For the Casimir
estimate that is the wrong direction, because the count is multiplied by
\(-2\|f\|^2\). Upward closure and whole-column selection are what make the
count exact. Section~\ref{sec:fail} gives an example where a partly selected
column breaks the theorem.
\end{remarks}

\begin{proposition}[The number of equal labels in other columns; Lean: \lean{count\_\allowbreak{}eqb}]\label{prop:5}
\[
\begin{gathered}
\text{For every }n\in\mathbb Z_{\ge0},\ \text{finite set }Q,\ \text{set }C,\
\gamma:Q\to C,\ b:Q\to L_n,\ S\subseteq Q,\ p\in S,\\
\mathcal T(\gamma,b)
\ \Longrightarrow\
m_{b(p)}=1+|\{q\in S:\gamma(q)\ne\gamma(p),\ b(q)=b(p)\}|.
\end{gathered}
\]
\end{proposition}

\begin{proof}
Partition the selected boxes of label \(b(p)\) into those in the column of
\(p\) and those in other columns. The first part contains \(p\), because
\(p\in S\), and distinctness makes it the singleton \(\{p\}\).
\end{proof}

The Lean statement assumes the full tableau condition, as here, although the
proof uses only distinctness, and \(S\) need not be a union of whole columns
in this proposition.

\subsection{Two columns}

The shorter column's labels are contained in the taller column's
labels. Each box in the shorter column has one match and supplies one
application of the one-box estimate. Proposition~\ref{prop:7} finds that
column directly from the tableau hypotheses. Proposition~\ref{prop:8}
compares sums over columns, where swaps of differently labelled boxes can
contribute.

Proposition~\ref{prop:6} partitions a sum for an arbitrary function \(F\).
Propositions~\ref{prop:7} and~\ref{prop:8} use a real symmetric kernel \(R\)
on pairs of boxes and allow \(N\) of either sign, as in Lean. In the proof of
Theorem~\ref{thm:A} they are applied with
\(R(p,q)=\operatorname{Re}\langle f,P_{pq}f\rangle\) and \(N=\|f\|^2\). The
hypothesis
\[
\forall p\in S,\ \forall c\in C\setminus\{\gamma(p)\},\qquad
\sum_{q\in S_c}R(p,q)\le N
\]
is called the \emph{one-box bound}: it is what Proposition~\ref{prop:3} gives
for a box \(p\) and a column \(c\) other than its own.

\begin{proposition}[Partition of cross-column pairs; Lean: \lean{sum\_\allowbreak{}sum\_\allowbreak{}ite\_\allowbreak{}col\_\allowbreak{}ne\_\allowbreak{}eq\_\allowbreak{}sum\_\allowbreak{}by\_\allowbreak{}col}, private]\label{prop:6}
\[
\begin{gathered}
\text{For every finite set }Q,\ \text{set }C,\ \gamma:Q\to C,\
S\subseteq Q,\ F:Q\times Q\to\mathbb R,\\
\sum_{p\in S}\ \sum_{\substack{q\in S\\\gamma(q)\ne\gamma(p)}}F(p,q)
=
\sum_{c\in C_S}\ \sum_{\substack{c'\in C_S\\c'\ne c}}
\ \sum_{p\in S_c}\ \sum_{q\in S_{c'}}F(p,q).
\end{gathered}
\]
\end{proposition}

\begin{proof}
The products \(S_c\times S_{c'}\) with \(c\ne c'\) in \(C_S\) partition the
ordered pairs of selected boxes in different columns: the pair \((p,q)\) lies
in the product with \(c=\gamma(p)\) and \(c'=\gamma(q)\) and in no other.
\end{proof}

The proposition is applied twice, to \(F=R\) and to
\(F(p,q)=N\mathbf 1_{b(p)=b(q)}\), where \(\mathbf 1\) is the indicator of the
stated condition. The two sums are then compared on the same ordered pairs
of columns.

\begin{proposition}[Comparison for two distinct columns; Lean: \lean{sum\_\allowbreak{}filter\_\allowbreak{}col\_\allowbreak{}le\_\allowbreak{}sum\_\allowbreak{}ite\_\allowbreak{}of\_\allowbreak{}bound}, private]\label{prop:7}
\[
\begin{gathered}
\text{For every }n\in\mathbb Z_{\ge0},\ \text{finite set }Q,\ \text{set }C,\
\gamma:Q\to C,\ b:Q\to L_n,\ S\subseteq Q,\\
R:Q\times Q\to\mathbb R,\ N\in\mathbb R,\\
\text{assume }\mathcal T(\gamma,b),\quad\mathcal U(\gamma,S),\quad
\forall p,q\in Q,\quad R(p,q)=R(q,p),\\
\forall p\in S,\ \forall c\in C\setminus\{\gamma(p)\},\qquad
\sum_{q\in S_c}R(p,q)\le N.
\\
\text{Then for every }c,c'\in C\text{ with }c\ne c',\\
\sum_{p\in S_c}\sum_{q\in S_{c'}}R(p,q)
\le\sum_{p\in S_c}\sum_{q\in S_{c'}}N\mathbf 1_{b(p)=b(q)} .
\end{gathered}
\]
\end{proposition}

\begin{proof}
Say that a box \(p\in S_c\) has a \emph{match} in \(S_{c'}\) if some
\(q\in S_{c'}\) has \(b(q)=b(p)\). By distinctness a match is unique.

First suppose every box of \(S_c\) has a match in \(S_{c'}\). For each
\(p\in S_c\) the inner sum on the right is then exactly \(N\), and the
one-box bound for \(p\) and the column \(c'\) says that the inner sum on the
left is at most \(N\). Summing over \(p\in S_c\) gives the claim.

Otherwise take \(p_*\in S_c\) whose label \(i_*=b(p_*)\) does not occur in
\(S_{c'}\). Let \(q\in S_{c'}\). Its label is not \(i_*\). If \(b(q)<i_*\),
upward closure from \(q\) supplies a box of label \(i_*\) in column \(c'\),
and whole-column selection puts that box in \(S_{c'}\), a contradiction.
Therefore \(b(q)>i_*\), and upward closure from \(p_*\) together with
whole-column selection gives \(q\) a match in \(S_c\). Now interchange the
two sums and use \(R(p,q)=R(q,p)\). For each \(q\in S_{c'}\), the one-box
bound for \(q\) and the column \(c\) bounds \(\sum_{p\in S_c}R(p,q)\) by
\(N\), and the unique match of \(q\) gives exactly \(N\) on the right.
Summing over \(q\in S_{c'}\) gives the claim.
\end{proof}

The statement and the proof are for every real \(N\), because the proof
compares exact counts of matches. In the application \(N=\|f\|^2\ge0\).

\begin{remarks}
In the second case of the proof any label \(i_*\) with
\(\ell_c\le i_*<\ell_{c'}\) works. Here \(\ell_a\) is the least label in
\(S_a\) when \(S_a\) is nonempty and is \(n\) when \(S_a\) is empty. The
argument uses only the presence of \(i_*\) in \(S_c\) and its absence from
\(S_{c'}\).

The statement allows empty columns. If \(S_c\) or \(S_{c'}\) is empty,
both double sums vanish. If \(p\in S\) and some column \(c\ne\gamma(p)\) has
\(S_c=\varnothing\), the one-box bound for \(p\) and \(c\) reads \(0\le N\).
Proposition~\ref{prop:8} uses only columns in \(C_S\).
\end{remarks}

\begin{proposition}[Cross-column comparison by equal labels; Lean: \lean{count\_\allowbreak{}cross}]\label{prop:8}
\[
\begin{gathered}
\text{For every }n\in\mathbb Z_{\ge0},\ \text{finite set }Q,\ \text{set }C,\
\gamma:Q\to C,\ b:Q\to L_n,\ S\subseteq Q,\\
R:Q\times Q\to\mathbb R,\ N\in\mathbb R,\\
\text{assume }\mathcal T(\gamma,b),\quad\mathcal U(\gamma,S),\quad
\forall p,q\in Q,\quad R(p,q)=R(q,p),\\
\forall p\in S,\ \forall c\in C\setminus\{\gamma(p)\},\qquad
\sum_{q\in S_c}R(p,q)\le N.
\\
\text{Then}\qquad
\sum_{p\in S}\ \sum_{\substack{q\in S\\\gamma(q)\ne\gamma(p)}} R(p,q)
\le
\sum_{p\in S}\ \sum_{\substack{q\in S\\\gamma(q)\ne\gamma(p),\ b(q)=b(p)}}N .
\end{gathered}
\]
\end{proposition}

\begin{proof}
Apply Proposition~\ref{prop:6} to both sides, with \(F=R\) on the left and
\(F(p,q)=N\mathbf 1_{b(p)=b(q)}\) on the right. Each side then runs over the
same ordered pairs of distinct active columns. Proposition~\ref{prop:7} gives
the inequality for every such pair, and addition proves the result.
\end{proof}

\begin{remarks}
In the two-dimensional example the boxes \(p_1\) and \(p_3\) have the unequal labels \(0\)
and \(1\), yet the swap \(P_{p_1p_3}\) has expectation \(1/2>0\). The swap
\(P_{p_2p_3}\) of the two boxes of label \(1\) also has expectation \(1/2\).
The total \(1/2+1/2=1\) over the column is exactly \(N\) times the one
equal-label match. The label \(b\) is fixed in the count, while the
coordinate assignment \(x\) varies in the inner product.

To count the bound by label, orient each unordered pair of
active columns from the shorter column, with either choice in a tie. Each
label \(i\) of the source column occurs once there and once in the target
column. The one-box bound for its box contributes at most \(N\), and symmetry
lets the same bound serve for both orders. Exactly \(\binom{m_i}{2}\)
unordered pairs of columns contain the label \(i\) in both columns, so the
total attached to the label \(i\) is \(2\binom{m_i}{2}N=m_i(m_i-1)N\).
\end{remarks}

\subsection{Assembly}

\begin{proposition}[The tableau count for a symmetric kernel; Lean: \lean{cas\_\allowbreak{}count}]\label{prop:9}
\[
\begin{gathered}
\text{For every }n\in\mathbb Z_{\ge0},\ \text{finite set }Q,\ \text{set }C,\
\gamma:Q\to C,\ b:Q\to L_n,\ S\subseteq Q,\\
R:Q\times Q\to\mathbb R,\ N\in\mathbb R,\\
\text{assume }\mathcal T(\gamma,b),\quad\mathcal U(\gamma,S),\quad
\forall p,q\in Q,\quad R(p,q)=R(q,p),\\
\forall p,q\in Q,\quad
\gamma(p)=\gamma(q)\ \land\ p\ne q\ \Longrightarrow\ R(p,q)=-N,\\
\forall p\in S,\ \forall c\in C\setminus\{\gamma(p)\},\qquad
\sum_{q\in S_c}R(p,q)\le N.
\\
\text{Then}\qquad
ndN+\sum_{p\in S}\sum_{\substack{q\in S\\q\ne p}}R(p,q)
\le \left(\sum_{i\in L_n}m_i(m_i+2i+1-n)\right)N.
\end{gathered}
\]
\end{proposition}

\begin{proof}
Split the ordered pairs of distinct selected boxes into same-column pairs
and cross-column pairs.

Within a column the hypothesis gives \(R(p,q)=-N\). Each unordered pair of
distinct boxes in a column has exactly one ordering with increasing label,
by distinctness. Count both of its orders at the box with the lower label.
Proposition~\ref{prop:4} says that \(p\) has \(n-1-b(p)\) partners of higher
label, so the same-column pairs contribute exactly
\[
-2N\sum_{p\in S}(n-1-b(p)).
\]
For the cross-column pairs, Proposition~\ref{prop:8} bounds the sum by one
\(N\) for each equal-label match across columns, and
Proposition~\ref{prop:5} says that \(p\) has \(m_{b(p)}-1\) such matches.
The three coefficients at label \(i\), in units of \(N\), are
\[
n-2(n-1-i)+(m_i-1)=m_i+2i+1-n.
\]
These terms account for the total after the column-pair comparison.
Grouping the \(m_i\) boxes of each label \(i\) gives the right side.
\end{proof}

\begin{remarks}
By heights, a column of height \(h_c\) contributes \(nh_cN\) from the
diagonal and exactly \(-h_c(h_c-1)N\) from its internal pairs, together
\(h_c(n+1-h_c)N\). A single active column has no cross-column pairs, so its
coefficient is exactly \(nh_c-h_c(h_c-1)\), and at \(h_c=n\) this is \(n\).
\end{remarks}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Set \(N=\|f\|^2\) and \(R(p,q)=\operatorname{Re}\langle f,P_{pq}f\rangle\).
By Proposition~\ref{prop:2}, and because the real part of the inner product
is real-linear in its second argument,
\[
\operatorname{Re}\langle f,Kf\rangle
=ndN+\sum_{p\in S}\sum_{\substack{q\in S\\q\ne p}}R(p,q).
\]
The kernel \(R\) is symmetric because \(P_{pq}=P_{qp}\). The alternation
hypothesis gives \(R(p,q)=-N\) for distinct boxes in one column. For
\(p\in S\) and a column \(c\ne\gamma(p)\), the tensor \(f\) alternates on
\(S_c\) and \(p\notin S_c\), so Proposition~\ref{prop:3} with \(B=S_c\) gives
\(\sum_{q\in S_c}R(p,q)\le N\). For an empty \(S_c\) this reads \(0\le N\).
These are the hypotheses of Proposition~\ref{prop:9}, and its conclusion is
the theorem.
\end{proof}

In the two-dimensional example \(N=1\). The diagonal term is \(nd=6\), the two
ordered pairs inside the first column give \(-2\), and the four ordered
cross-column pairs give \(2\cdot(1/2+1/2)=2\). So
\(\operatorname{Re}\langle f,Kf\rangle=6-2+2=6\), the coefficient, and \(f\)
attains the bound.

\subsection{Proof of Theorem~\ref{thm:B}}\label{sec:proofB}

This subsection is \notlean.

\emph{Part (a).} Split the coefficient into
\(\sum_i m_i[n-2(n-1-i)]\) and \(\sum_i m_i(m_i-1)\).
For the first sum a column of height \(h\) contributes
\(nh-2(0+\cdots+(h-1))=h(n+1-h)\).
The second sum counts ordered equal-label matches. Distinctness puts the
matched boxes in different columns. By the Observation,
\[
\sum_i m_i(m_i-1)=2\sum_{\{c,c'\}\subseteq C_S}\min(h_c,h_{c'}).
\]
Adding the two sums proves (a).

\emph{Part (b).} Let \(c\ne c'\) be active columns. The tensor \(f\)
alternates on \(S_{c'}\), and each \(p\in S_c\) lies outside \(S_{c'}\), so
the identity at the end of the proof of Proposition~\ref{prop:3} applies with
\(B=S_{c'}\) and \(s=h_{c'}\). Summing it over \(p\in S_c\) gives the
\emph{pair-deficit identity}
\begin{equation}\label{eq:pairdeficit}
h_c\|f\|^2-\operatorname{Re}\langle f,X_{cc'}f\rangle
=\frac{1}{h_{c'}+1}\sum_{p\in S_c}\|f-Y_pf\|^2,\qquad
Y_p=\sum_{q\in S_{c'}}P_{pq}.
\end{equation}
Use either column as the source \(c\). Partition the ordered pairs in
Proposition~\ref{prop:2} by column. Each within-column swap contributes
\(-\|f\|^2\), so
\[
\operatorname{Re}\langle f,Kf\rangle
=\Bigl(nd-\sum_{c\in C_S}h_c(h_c-1)\Bigr)\|f\|^2
+\sum_{c\in C_S}\ \sum_{\substack{c'\in C_S\\c'\ne c}}
\operatorname{Re}\langle f,X_{cc'}f\rangle ,
\]
Since \(X_{cc'}=X_{c'c}\), each unordered pair occurs twice.
Substitute \eqref{eq:pairdeficit} with \(h_c\le h_{c'}\) for both occurrences. Since \(nd-\sum_c h_c(h_c-1)=\sum_c h_c(n+1-h_c)\), part (a) turns the
result into part (b).

\emph{Part (c).} The right side of (b) is a sum of nonnegative terms.

\emph{Derivation of \eqref{eq:heights}.} If any column has height greater
than \(n\), alternation forces \(f=0\). Otherwise give the boxes in each
column of height \(h\) the labels \(n-h,\ldots,n-1\), one per box. This
satisfies the tableau condition and leaves \(f\) and \(K\) unchanged.
Apply Theorem~\ref{thm:A} and use part (a) for its coefficient.

\section{Why simpler estimates fail}\label{sec:fail}

These comparisons are \notlean. Throughout, \(N=\|f\|^2\).

\subsection{The column signs must be kept}

For \(n>0\) the sum of the \(d(d-1)\) ordered swaps of selected boxes has
largest eigenvalue \(d(d-1)\) on the whole tensor space, attained on fully
symmetric tensors. With the diagonal term, the largest eigenvalue of \(K\) on
the whole space is \(nd+d(d-1)\). With a single active column of height
\(d\le n\), every swap of distinct selected boxes acts on \(f\) by \(-1\) and
the exact coefficient is \(nd-d(d-1)\). An estimate that ignores the
alternation therefore has excess \(2d(d-1)\). At \(n=d=2\) the two
coefficients are \(6\) and \(2\), an excess of \(4\).

Alternation within columns does not exclude all symmetric tensors. At
\(n=2\) with two columns of one box each, Proposition~\ref{prop:2} gives
\(K=4\,\mathrm{Id}+2P_{p_1p_2}\), where \(p_1,p_2\) are the two boxes. The
alternation hypothesis is empty for such columns, so both the symmetric and
the alternating tensors are admissible, with eigenvalues \(6\) and \(2\). The
coefficient of Theorem~\ref{thm:A} is \(6\) here. So the theorem has to bound
every admissible tensor, and computing \(K\) on one distinguished vector does
not do that.

\subsection{The swaps must be grouped by column}

Each swap is unitary, so Cauchy--Schwarz bounds each
\(\operatorname{Re}\langle f,P_{pq}f\rangle\) by \(N\). For one box and a
target set of \(s\) boxes this gives \(sN\), which agrees with
Proposition~\ref{prop:3} at \(s=1\) and loses \((s-1)N\) for \(s>1\). For two
columns of heights \(h_c\) and \(h_{c'}\), the separate estimates total
\(2h_ch_{c'}N\) over the two orders. Applying the one-box bound in each order
as it stands gives \((h_c+h_{c'})N\). Using the symmetry \(P_{pq}=P_{qp}\) to
apply it from the shorter column in both orders gives
\(2\min(h_c,h_{c'})N\). At equal heights the first and last are \(2h_c^2N\)
and \(2h_cN\). At heights \(3\) and \(1\) the last two are \(4N\) and \(2N\).

For two full columns at \(n=2\), the diagonal gives \(8N\) and the pairs
inside the columns give \(-4N\). The separate estimates add \(8N\), for a
total of \(12N\). The grouped bound adds \(4N\), for a total of \(8N\), which
is the coefficient of Theorem~\ref{thm:A}.

\subsection{Whole columns are needed}

At \(n=2\) take a column with labels \(0,1\) and select only its box of label
\(0\). The selected box has no selected box above it, although
\(n-1-b(p)=1\), so the count of Proposition~\ref{prop:4} fails. The theorem
fails with it. The tensor \(e_0\otimes e_1-e_1\otimes e_0\) alternates on the
column. By Proposition~\ref{prop:2} the Casimir of the one selected box is
\(2\,\mathrm{Id}\). The multiplicities \(m_0=1\), \(m_1=0\) give the
coefficient \(0\), and the bound would read \(2\|f\|^2\le0\).

The height-one coefficient is \(1\cdot(2+1-1)=2\). The retained label
is \(0\), whereas a tableau column of height one at dimension two carries
label \(1\). If each selected subcolumn is closed upward in the labels,
Theorem~\ref{thm:A} still applies after reassigning the unselected boxes.
Put each unselected box in a new column of its own and give it label
\(n-1\). The new data meet the tableau, selection and alternation
hypotheses. The selected slots, \(K\) and the \(m_i\) are unchanged.

\section{The classical proofs}\label{sec:classical}

The following proofs and comparisons are \notlean. The literature
search did not find the archive's coordinate proof in the sources cited
here.

\subsection{The highest-weight proof}\label{sec:hw}

For each active column \(c\), normalized alternation
identifies \(\bigwedge^{h_c}\mathbb C^n\) with the tensors on the slots of
\(S_c\) that alternate. A basis wedge of height \(h\) maps to the signed sum
of its \(h!\) orderings divided by \(\sqrt{h!}\). The orderings are distinct
orthonormal basis tensors. So every tensor of Theorem~\ref{thm:A} lies in
\[
\Bigl(\bigotimes_{c\in C_S}\textstyle\bigwedge^{h_c}\mathbb C^n\Bigr)\otimes\mathcal V',
\]
where \(\mathcal V'\) is the tensor space of the unselected slots, and \(K\)
acts on the first factor and as the identity on \(\mathcal V'\).

For the Schur-module construction from column exterior powers and exchange
relations, see Fulton, \S 8.1, especially (4) \cite{Fulton}. For the
Young-symmetrizer construction of Schur functors, see Fulton--Harris,
\S 6.1 \cite{FultonHarris}.

The tensor product is a finite-dimensional unitary representation of
\(U(n)\), so it decomposes as an orthogonal direct sum of irreducibles
(Etingof, Proposition~11.13 \cite{Etingof}). The operator \(K\) is
the Casimir of the complexified Lie algebra action. On a constituent of
highest weight
\(\mu=(\mu_1\ge\cdots\ge\mu_n)\) it acts by the scalar
\[
\Gamma_n(\mu)=\sum_{j=1}^n\mu_j(\mu_j+n+1-2j).
\]
Etingof gives
highest-weight theory and the Casimir scalar \((\mu,\mu+2\rho)\) on a
highest-weight representation of a semisimple Lie algebra
\cite[lectures 25--26, Lemma~26.6]{Etingof}.
Yang computes the Harish-Chandra projection of \(\sum_{i,j}E_{ij}E_{ji}\) as
\(\sum_i E_{ii}^2+\sum_{i<j}(E_{ii}-E_{jj})\), equivalently
\(\sum_i\bigl(E_{ii}^2+(n+1-2i)E_{ii}\bigr)\), which is \(\Gamma_n(\mu)\) at
the highest weight \cite[Example~5.4]{Yang}. Perelomov and Popov give the
Casimir eigenvalues for the unitary group \cite[\S 2]{PerelomovPopov}. The
normalization here is that of \(\mathfrak{gl}_n\), with the scalar direction
included. For \(n>0\) the trace-form operator of \(\mathfrak{sl}_n\) would
subtract \(d^2/n\) times the identity; Gross and Taylor's formula is written
with that subtraction \cite[(2.1)]{GrossTaylor}.

Weights are taken with respect to the reversed basis
order \(e_{n-1},e_{n-2},\ldots,e_0\), so the \(j\)-th basis vector is
\(e_{n-j}\). The order is reversed because a column of height \(h\) carries
the labels \(n-h,\ldots,n-1\): its highest wedge
\(e_{n-1}\wedge\cdots\wedge e_{n-h}\) uses the first \(h\) basis vectors in
this order. Put
\[
\lambda_j=m_{n-j}\qquad(1\le j\le n).
\]
By the Observation, \(\lambda_j\) is the number of active columns of height
at least \(j\). So \(\lambda\) is a partition, it is the weight of the tensor
product of the highest wedges of the active columns, and, putting \(j=n-i\),
\[
\Gamma_n(\lambda)=\sum_{j=1}^n\lambda_j(\lambda_j+n+1-2j)
=\sum_{i\in L_n}m_i(m_i+2i+1-n).
\]

\begin{proposition}[Dominance comparison; \notlean]\label{prop:10}
Let \(n\ge1\).
\begin{itemize}
\item[(i)] If \(\mu\) is the highest weight of an irreducible constituent of
  \(\bigotimes_{c\in C_S}\bigwedge^{h_c}\mathbb C^n\), then
  \(\mu_1+\cdots+\mu_k\le\lambda_1+\cdots+\lambda_k\) for \(1\le k\le n\),
  with equality at \(k=n\).
\item[(ii)] If \(\mu\) is a dominant weight satisfying the inequalities and
  the equality of (i), then \(\Gamma_n(\mu)\le\Gamma_n(\lambda)\), with
  equality only for \(\mu=\lambda\).
\end{itemize}
\end{proposition}

\begin{proof}
(i) The weight \(\mu\) is a weight of the product of exterior powers, so it
is a sum of weights of basis wedges, one for each active column. A basis
wedge in column \(c\) uses distinct basis vectors, so at most
\(\min(k,h_c)\) of them lie among the first \(k\) in the reversed order.
Thus the first \(k\) coordinates of \(\mu\) sum to at most
\(\sum_{c\in C_S}\min(k,h_c)=\sum_{j=1}^k\lambda_j\), with equality at
\(k=n\) because both weights have degree \(d\).

(ii) Put \(D_k=\sum_{j=1}^k(\lambda_j-\mu_j)\) and
\(v_j=\lambda_j+\mu_j+n+1-2j\). Then \(D_k\ge0\) and \(D_n=0\). The
difference \(\Gamma_n(\lambda)-\Gamma_n(\mu)\) is the sum of
\((\lambda_j-\mu_j)v_j\), which by summation by parts equals
\[
\sum_{k=1}^{n-1}D_k(v_k-v_{k+1}),
\]
the boundary term vanishing because \(D_n=0\). Since both weights are
dominant, \(v_k-v_{k+1}\ge2\). So the difference is nonnegative, and it
vanishes only if every \(D_k\) is zero, that is, only if \(\mu=\lambda\).
\end{proof}

The comparison of the shifted squared norms, with equality only at the
highest weight, is the type A case of Humphreys, \S 13.4, Lemmas B--C
\cite{Humphreys}. The central contribution is constant here because the
total weight is fixed. Etingof uses the same Casimir comparison for the
summand generated by highest-weight vectors, then treats exterior powers
and determinant twists \cite[Proposition~27.1 and \S\S 27.2--27.3]{EtingofGL}.

Now decompose a tensor \(f\) of Theorem~\ref{thm:A} orthogonally along the
constituents. The quadratic form
\(\operatorname{Re}\langle f,Kf\rangle\) is the sum of
\(\Gamma_n(\mu)\) times the squared norms of the components, and
Proposition~\ref{prop:10} bounds each \(\Gamma_n(\mu)\) by
\(\Gamma_n(\lambda)\). This proves Theorem~\ref{thm:A} for \(n\ge1\). The
comparison uses only which weights occur. The exterior Pieri rule gives
the multiplicities (Gleizer--Postnikov, Proposition~2.1
\cite{GleizerPostnikov}).

The bound is sharp. For \(n>0\), the tensor product of the highest
wedges of the active columns, tensored with any nonzero column-alternating
tensor on the unselected slots, is a highest-weight vector of weight
\(\lambda\). So \(K\) multiplies it by \(\Gamma_n(\lambda)\), and the
coefficient of Theorem~\ref{thm:A} is attained. In particular,
alternating the basis tensor \(x=b\) within each column gives a nonzero
product of these wedges. Let \(A_{\mathrm{out}}\subseteq\mathcal V'\) be the
column-alternating subspace on the unselected slots. By
Proposition~\ref{prop:10}, the admissible equality space is
\(L_\lambda\otimes A_{\mathrm{out}}\), where \(L_\lambda\) is the Cartan
component, the unique
summand of largest highest weight, generated by the tensor of highest-weight
vectors \cite[\S 1, p.~309]{Baur}. For two irreducible factors the Cartan
component has highest weight equal to the sum of their highest weights and
occurs once (Baur, 2003, \S 1, p.~309 \cite{Baur}). The same statement for
more factors follows by iteration. See also
\cite[Chapter~II, Proposition~3.2, p.~21]{BaurThesis}.

The passage between the two forms of the coefficient
in Theorem~\ref{thm:B}(a), by labels, which are the rows of the diagram, and
by heights, which are its columns, also has precedents. Gross converts the
Casimir formula between rows and columns by pairing indicators of nested
rows and counting overlaps \cite[Appendix~A.1]{Gross}, and Gross and Taylor
state the row and column formula \cite[(2.1)--(2.2)]{GrossTaylor}.

\subsection{Exterior transfer}\label{sec:transfer}

Exterior transfer gives another formula for the pair deficit
\eqref{eq:pairdeficit}. Fix two active columns \(c\ne c'\) and work in
\(\bigwedge^{h_c}\mathbb C^n\otimes\bigwedge^{h_{c'}}\mathbb C^n\), realized
by normalized alternation as in Section~\ref{sec:hw}. Let \(A_i\) be
contraction by \(e_i\) and \(A_i^\dagger\) exterior multiplication by
\(e_i\). For the inner products that make normalized alternation isometric,
\(A_i^\dagger\) is the adjoint of \(A_i\). The \emph{transfer} from \(c\) to
\(c'\) is \(T=\sum_iA_i\otimes A_i^\dagger\), with target degrees
\((h_c-1,h_{c'}+1)\). Exterior degree \(n+1\) is zero. The transfer removes a basis vector from
the first wedge and inserts it in the second. The transfer in the opposite
direction is \(T'=\sum_iA_i^\dagger\otimes A_i\).

\begin{proposition}[Transfer squares; \notlean]\label{prop:11}
On \(\bigwedge^{h_c}\mathbb C^n\otimes\bigwedge^{h_{c'}}\mathbb C^n\),
\[
T^\dagger T=h_c\,\mathrm{Id}-X_{cc'},\qquad
T'^\dagger T'=h_{c'}\,\mathrm{Id}-X_{cc'} .
\]
Consequently
\(\operatorname{Re}\langle f,X_{cc'}f\rangle\le\min(h_c,h_{c'})\|f\|^2\) for
every tensor \(f\) that alternates on \(S_c\) and on \(S_{c'}\).
\end{proposition}

\begin{proof}
Contraction and exterior multiplication satisfy
\(A_iA_j^\dagger=\delta_{ij}\mathrm{Id}-A_j^\dagger A_i\), and
\(\sum_iA_i^\dagger A_i=h_c\,\mathrm{Id}\) on \(\bigwedge^{h_c}\mathbb C^n\).
Hence
\[
T^\dagger T=\sum_{i,j}A_i^\dagger A_j\otimes A_iA_j^\dagger
=h_c\,\mathrm{Id}-\sum_{i,j}A_i^\dagger A_j\otimes A_j^\dagger A_i .
\]
The operator \(A_i^\dagger A_j\) is the action on the wedge induced by the
matrix unit \(E_{ij}\) of \(\mathfrak{gl}_n\). In exterior degree one it acts
as the matrix unit itself. Under normalized alternation the induced action
is the sum
\(\sum_{p\in S_c}E^{(p)}_{ij}\) over the slots of the column. The double sum
is therefore
\(\sum_{p\in S_c}\sum_{q\in S_{c'}}\sum_{i,j}E^{(p)}_{ij}E^{(q)}_{ji}\), which
is \(X_{cc'}\) by Proposition~\ref{prop:1}, since \(p\ne q\). Exchanging the
roles of the two columns gives the identity for \(T'\). Both squares are
positive semidefinite, which gives the bound.
\end{proof}

Comparing Proposition~\ref{prop:11} with \eqref{eq:pairdeficit} gives,
for \(f\) as in the proposition,
\[
\|Tf\|^2=h_c\|f\|^2-\operatorname{Re}\langle f,X_{cc'}f\rangle
=\frac{1}{h_{c'}+1}\sum_{p\in S_c}\|f-Y_pf\|^2 .
\]
Thus \(Y_pf=f\) for every box of the shorter column exactly when the
transfer out of the shorter column vanishes. This is the one-box
exchange condition. The corresponding exterior-power relations in the
Schur-module presentation are given by Fulton \cite[\S 8.1]{Fulton}
and Akin--Buchsbaum--Weyman \cite[\S II]{AkinBuchsbaumWeyman}.
On a product of highest wedges, exterior multiplication repeats a
basis vector in the taller column, so the transfer vanishes.

For the commuting actions and exterior transfers, see
Cautis--Kamnitzer--Morrison, \S 4.2, taking \(q=1\) in Lemma~4.2.3
\cite{CKM}. Howe gives the commuting actions in
\cite[Theorem~8 and example~(d)]{Howe} and treats skew Howe duality
in \cite{Howe1995}. The archive uses slot matrix units for the contraction
and counts labels to assemble the bound. After contraction its pair
estimate uses slot permutations.

\subsection{The content formula}

By Proposition~\ref{prop:2}, \(K=nd\,\mathrm{Id}+2Z\), where \(Z\) is the sum of
the transpositions of the \(d\) selected slots, each unordered pair taken
once. Schur--Weyl duality decomposes the tensor power on the selected slots
into constituents indexed by partitions \(\mu\) of \(d\) with at most
\(n\) rows \cite[Theorem~27.3]{EtingofGL}. The content of a box is its
column index minus its row index. On the constituent of shape \(\mu\), the
operator \(Z\) acts by the sum of the contents of the boxes of \(\mu\)
\cite[(4.1) and Proposition~4.1]{Cesi}. Okounkov and Vershik obtain the same
scalar from the operators of their (2.1), using their Proposition~6.2 and
Theorem~6.4 \cite{OkounkovVershik}. Twice the content sum
is \(\sum_j\mu_j(\mu_j+1-2j)\), so adding \(nd\) gives \(\Gamma_n(\mu)\).

In the projector calculation, the sum \(Y\) is a Jucys--Murphy element.
In Young's seminormal representation its eigenvalue is the content of
the box added at the branching step \cite[\S 2, (7)--(9)]{Molev}.
For a column of positive height \(s\), one can add a box at the right of
the first row (content \(1\)) or below the column (content \(-s\)). The
empty partition has one addable box, of content \(0\), and \(Y=0\).
Jucys studied symmetric polynomials in these elements and the center
\cite{Jucys1974}. Murphy gives a construction of the seminormal
representation \cite{Murphy}.

Column alternation restricts the shapes. A shape \(\mu\) that supports the
column signs occurs in the representation induced from the sign character of
the product of the symmetric groups of the columns. Twisting by the sign
character turns this into occurrence of the conjugate shape \(\mu'\) in the
Young permutation module of the sorted column heights \(\alpha\). Occurrence
there forces \(\mu'\) to dominate \(\alpha\): this is the necessity of
dominance in Young's rule \cite[Theorem~6.5 and \S 6.9]{HazewinkelMartin}.
Conjugation reverses dominance, and conjugation of the shape corresponds to
the sign twist \cite[I.1, (1.11), and I.7, Example~2]{Macdonald}. So \(\mu\)
is dominated by the conjugate of \(\alpha\), which is \(\lambda\), and
Proposition~\ref{prop:10}(ii) gives \(\Gamma_n(\mu)\le\Gamma_n(\lambda)\).
For the converse in Young's rule, see
\cite[\S 6.10]{HazewinkelMartin} and the introduction of
\cite{HazewinkelVorst}.

\section{The role of the theorem in the archive}\label{sec:role}

This section paraphrases the Lean declarations in Table~\ref{tab:application}.

\subsection{The use of the bound}

The one caller of the theorem passes it to a step that the archive calls
coefficient gluing. That step is part of the archive's proof that regular
algebraic cuspidal representations of positive rank over totally complex
number fields are cohomological. The result belongs to the classical
comparison of regular algebraicity and archimedean cohomology for cuspidal
representations of \(\mathrm{GL}_n\) (Clozel, Lemme~3.14 \cite{Clozel}, as
used at the start of the proof of Grobner--Raghuram's
Theorem~6.3 \cite{GrobnerRaghuram}).

Coefficient gluing applies Theorem~\ref{thm:A} at the rank of the
representation, written \(n\) here, with the following data. The slots are
numbered by an initial segment of the natural numbers, and the columns are
indexed by natural numbers. Each slot is attached to an embedding \(\tau\)
of the number field, and \(S\) is the fiber of one embedding, the set of all
slots attached to \(\tau\). The fiber is a union of whole columns, because
the column index determines the embedding. The tensor is \(f=Jv\), where
\(v\) is an arbitrary vector of a finite-dimensional coefficient
representation and \(J\) is an isometric embedding of that representation
into the column-alternating tensors, constructed in
Section~\ref{sec:supply}.

The embedding \(J\) intertwines the generators. So the Casimir of the
coefficient representation at \(\tau\) is \(J^\dagger K^{\mathrm{tw}}_\tau J\),
where \(K^{\mathrm{tw}}_\tau\) is the Casimir at \(\tau\) on the tensor
space, formed from twisted generators. Since \(\|Jv\|=\|v\|\), the quadratic
form of the coefficient Casimir on \(v\) is the form of
\(K^{\mathrm{tw}}_\tau\) on \(Jv\). The twisted generators are the
\(G_{ii'}\) of Section~\ref{sec:operators} with a scalar \(t\), the diagonal
twist, subtracted on the diagonal. A shift identity in the archive shows
that the twist changes the Casimir by the scalar \(-2t|S|+nt^2\). On this fiber \(m_i=\nu_\tau(i)\) (Section~\ref{sec:supply}). The archive's
identity \lean{arith} gives
\[
\sum_{i=0}^{n-1}\nu_\tau(i)(\nu_\tau(i)+2i+1-n)
       -2t\sum_{i=0}^{n-1}\nu_\tau(i)+nt^2=\kappa_\tau,
\]
where \(\kappa_\tau\) is the automorphic Casimir scalar at \(\tau\).
The condition \lean{IsSmall} requires that ceiling for every coefficient
vector. Any positive excess in the tableau coefficient would survive
the shift.

With the automorphic action unitary up to twist and the trace scalars
opposite, the archive obtains the Casimir difference
\[
D=2\sum_\tau\bigl(I\otimes K_{\mathrm{coeff},\tau}-\kappa_\tau I\bigr),
\qquad K_{\mathrm{coeff},\tau}=J^\dagger K^{\mathrm{tw}}_\tau J.
\]
The fiber estimates give \(\operatorname{Re}\langle Dv,v\rangle_B\le0\) for
the archive's invariant Hermitian form \(B\) on the product of the
automorphic and coefficient modules. In the Kuga calculation on an
invariant cochain \(\omega\) of degree \(q\), the real quadratic form
\(\operatorname{Re}\langle\omega,\mathrm{kDel}\,d\omega\rangle\) is the sum of these
Casimir forms on the values of \(\omega\) minus a nonnegative term.
In the archive's cochain normalization,
\(\|d\omega\|^2=(q+1)\operatorname{Re}\langle\omega,\mathrm{kDel}\,d\omega\rangle\).
It follows that \(d\) vanishes in every degree. The
nonzero cochain constructed below then represents a nonzero cohomology
class. For the classical Laplacian identity, see Borel--Wallach,
ch.~II, \S 2.4 and Theorem~2.5(iii) \cite{BorelWallach}.

\subsection{Where the hypotheses come from}\label{sec:supply}

For a regular algebraic cuspidal representation the
weights \(l_\tau(\cdot)\) at each embedding \(\tau\) are distinct integers.
The \(K\)-type construction sorts them in decreasing order,
\(l_\tau(w_\tau(0))>l_\tau(w_\tau(1))>\cdots\), sets
\(t=\sum_{\tau,j}|l_\tau(j)|\), and puts
\[
\nu_\tau(i)=t-l_\tau(w_\tau(i))-i .
\]
The first value \(\nu_\tau(0)\) is nonnegative by the choice of \(t\). The
difference \(\nu_\tau(i+1)-\nu_\tau(i)\) is the gap between two successive
weights minus one, which is nonnegative because the weights are distinct
integers. So \(\nu_\tau\) is nonnegative and nondecreasing. The slots are the
triples \((\tau,i,r)\) with \(0\le r<\nu_\tau(i)\). The column of
\((\tau,i,r)\) is coded by the pair \((\tau,r)\), and its label is \(i\). A
label then determines at most one slot in a column, which is distinctness.
Since \(\nu_\tau\) is nondecreasing, \(r<\nu_\tau(i)\) implies
\(r<\nu_\tau(i')\) for every \(i'>i\), which is upward closure. For the fiber
of \(\tau\) the multiplicities are \(m_i=\nu_\tau(i)\).

To obtain a compact-group invariant tensor, the archive enlarges the slot set by two
copies of the pairs \(r<i\), indexed by one embedding from each conjugate
pair. The two copies together add \(i\) occurrences of the label \(i\) at
each embedding \(\tau\), so the enlarged multiplicity is
\(\nu_\tau(i)+i=t-l_\tau(w_\tau(i))\). Each factor
\(u+l_\tau(w_\tau(i))+\nu_\tau(i)+i\) of the transferred quantum determinant
is therefore \(u+t\). A step called spherical descent uses the resulting
eigenvalue \((u+t)^n\) to obtain a tensor fixed by the compact group. The
archive takes the signed column sum of that tensor. A transposition inside a
column reindexes the terms of this sum with the opposite sign, and this is
the source of the alternation hypothesis. The slot data for the Casimir
bound use the original multiplicities \(\nu_\tau(i)\).

The Young step supplies a nonzero paired alternation
(\lean{altPair}). The cochain contracts the added pairs against Hermitian
matrix entries and alternates in its arguments. In \lean{om\_ne}, the
archive shows that if all these tests vanished, every coordinate of the
paired alternation would vanish. The cochain is therefore nonzero and
inherits the swap signs on the original slots. Evaluating at a nonzero
cochain value and applying a detecting linear functional gives a nonzero
scalar tensor with the same signs.

The tensor action commutes with the within-column swaps. The archive
chooses a stable subspace of least dimension among those pairing
nontrivially with the scalar tensor in the alternating space. An
orthonormal basis of that subspace gives the intertwining isometry \(J\)
from the coefficient module and ensures that its image alternates on
each column.

The row lengths in the reversed basis order are
\(\lambda_j=\nu_\tau(n-j)\). Subtracting the diagonal scalar \(t\)
changes the highest weight to \(\lambda-t(1,\ldots,1)\), as in a twist
by \(\det^{-t}\). With \(\rho_j=(n+1-2j)/2\),
\[
\lambda_j+\rho_j-t=-\bigl(l_\tau(w_\tau(n-j))+(n-1)/2\bigr).
\]
Thus the shifted weights have infinitesimal character opposite to the
automorphic one in the archive's normalization. The Casimir scalar is
the squared norm of the shifted weight plus \(\rho\), less
\(\|\rho\|^2\).

\subsection{From cohomology to the main theorem}

The archive supplies Clozel cohomologicality as a field of
\lean{published\_results\_eigen}. A second field uses
\lean{regularAlgebraicPurity\_\allowbreak{}of\_\allowbreak{}clozel} to pair cohomologicality with
Clozel purity. This packages the purity assertion for regular algebraic
representations among the inputs to the argument using theta integrals
and local matching. The resulting
\lean{EveryCharacter} theorem gives nonvanishing to the right of the
critical line for all Dirichlet characters, except at the pole of the
principal character at \(s=1\). The ordinary Riemann hypothesis follows by applying
\lean{Formalism.VW.rh\_of\_every} to that result.

\section{Concordance with the Lean}\label{sec:concordance}

The declarations in Tables~\ref{tab:results} and~\ref{tab:aux} are in the
namespace \lean{PositivityTheory.\allowbreak{}Rg.\allowbreak{}Cz}.

The five proof files \lean{CasBoundHolds.\allowbreak{}lean}, \lean{Expand.\allowbreak{}lean}, \lean{ReSwapSumLe.\allowbreak{}lean},
\lean{CountSame.\allowbreak{}lean} and \lean{CountCross.\allowbreak{}lean} are in the folder\newline
\path{Development/WeilBound/RepresentationTheoryGL/CasimirAlgebra/KugaCoordinates/CasimirBounds/}.

The files \lean{KTypeData.\allowbreak{}lean} and \lean{StepFormula.\allowbreak{}lean} are in
\path{Development/WeilBound/RepresentationTheoryGL/CasimirAlgebra/TensorRelationsGL/}.
Line numbers refer to the archive of 20 November 2026. Private declarations
are listed by their source name.

{\small
\setlength{\LTpre}{8pt}\setlength{\LTpost}{8pt}
\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}L{.24\dimexpr\linewidth-24pt\relax}L{.30\dimexpr\linewidth-24pt\relax}L{.46\dimexpr\linewidth-24pt\relax}@{}}
\caption{Results and their Lean declarations.}\label{tab:results}\\
\toprule
\textbf{Result} & \textbf{Declaration} & \textbf{File and lines} \\
\midrule
\endfirsthead
\toprule
\textbf{Result} & \textbf{Declaration} & \textbf{File and lines} \\
\midrule
\endhead
\midrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:A}. Tableau Casimir bound & \lean{casBound\_\allowbreak{}holds} & \lean{CasBoundHolds.\allowbreak{}lean:9\textendash{}32}. Statement \lean{CasBound} in \lean{StepFormula.\allowbreak{}lean:88\textendash{}94}. Expansion at lines 11\textendash{}19, symmetry 21\textendash{}22, same-column value 23\textendash{}24, one-box bound 25\textendash{}32. \\
Proposition~\ref{prop:1}. Contraction of two slot matrix units & \lean{pair\_\allowbreak{}apply} & \lean{Expand.\allowbreak{}lean:32\textendash{}55} \\
Proposition~\ref{prop:2}. Slot expansion & \lean{cas\_\allowbreak{}expand'} & \lean{Expand.\allowbreak{}lean:66\textendash{}92} \\
Proposition~\ref{prop:3}. One outside box & \lean{re\_\allowbreak{}swapSum\_\allowbreak{}le'} & \lean{ReSwapSumLe.\allowbreak{}lean:29\textendash{}83}. Product identity at lines 47\textendash{}50, \(P_{pq}(Yf)\) 37\textendash{}55, \(Y^2f\) 56\textendash{}60, \(Yg=-sg\) 62\textendash{}64, \(\|g\|^2=(s+1)\langle f,g\rangle\) 65\textendash{}68, conclusion 74\textendash{}83. \\
Proposition~\ref{prop:4}. Higher labels & \lean{count\_\allowbreak{}up} & \lean{CountSame.\allowbreak{}lean:22\textendash{}44} \\
Proposition~\ref{prop:5}. Equal labels & \lean{count\_\allowbreak{}eqb} & \lean{CountSame.\allowbreak{}lean:46\textendash{}69} \\
Proposition~\ref{prop:6}. Partition of cross-column pairs & \lean{sum\_\allowbreak{}sum\_\allowbreak{}ite\_\allowbreak{}col\_\allowbreak{}ne\_\allowbreak{}eq\_\allowbreak{}sum\_\allowbreak{}by\_\allowbreak{}col} (private) & \lean{CountCross.\allowbreak{}lean:59\textendash{}83} \\
Proposition~\ref{prop:7}. Comparison for two distinct columns & \lean{sum\_\allowbreak{}filter\_\allowbreak{}col\_\allowbreak{}le\_\allowbreak{}sum\_\allowbreak{}ite\_\allowbreak{}of\_\allowbreak{}bound} (private) & \lean{CountCross.\allowbreak{}lean:28\textendash{}57}. First case at lines 35\textendash{}39, second case 40\textendash{}49, interchange and symmetry 50\textendash{}57. \\
Proposition~\ref{prop:8}. Cross-column comparison & \lean{count\_\allowbreak{}cross} & \lean{CountCross.\allowbreak{}lean:85\textendash{}102}. Uses the lemmas for Propositions~\ref{prop:6} and~\ref{prop:7}. \\
Proposition~\ref{prop:9}. Tableau count & \lean{cas\_\allowbreak{}count} & \lean{CountCross.\allowbreak{}lean:104\textendash{}153}. Split into same-column and cross-column pairs at lines 112\textendash{}124, same-column count 126\textendash{}131, equal labels 132\textendash{}137, Proposition~\ref{prop:8} at 138, sum per box 146\textendash{}153. \\
Theorem~\ref{thm:B}, Propositions~\ref{prop:10} and~\ref{prop:11}, the Observation & \multicolumn{2}{l}{Supplementary.} \\
\end{longtable}
}

{\small
\setlength{\LTpre}{8pt}\setlength{\LTpost}{8pt}
\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}L{.30\dimexpr\linewidth-24pt\relax}L{.26\dimexpr\linewidth-24pt\relax}L{.44\dimexpr\linewidth-24pt\relax}@{}}
\caption{Definitions and auxiliary lemmas in the import closure.}\label{tab:aux}\\
\toprule
\textbf{Declaration} & \textbf{File and lines} & \textbf{Role in this document} \\
\midrule
\endfirsthead
\toprule
\textbf{Declaration} & \textbf{File and lines} & \textbf{Role in this document} \\
\midrule
\endhead
\midrule
\endfoot
\bottomrule
\endlastfoot
\lean{TV}, \lean{eAt}, \lean{tE}, \lean{pm} & \lean{KTypeData.\allowbreak{}lean:12\textendash{}27} & The space \(\mathcal V\), the matrix unit \(E^{(p)}_{ii'}\), the generators with a coefficient-module term, and the action of a slot permutation (Section~\ref{sec:operators}). \\
\lean{IsTab} & \lean{KTypeData.\allowbreak{}lean:51\textendash{}52} & The tableau condition \(\mathcal T(\gamma,b)\). \\
\lean{CasBound} & \lean{StepFormula.\allowbreak{}lean:88\textendash{}94} & The statement of Theorem~\ref{thm:A}: hypotheses at lines 88\textendash{}90, conclusion 91\textendash{}94. \\
\lean{eAt\_\allowbreak{}applyC} & \lean{Expand.\allowbreak{}lean:12\textendash{}15} & The coordinate formula for a matrix unit. \\
\lean{tE\_\allowbreak{}zero\_\allowbreak{}apply} & \lean{Expand.\allowbreak{}lean:17\textendash{}20} & With the coefficient-module term set to zero a generator is the sum of the slot matrix units. \\
\lean{sum4} & \lean{Expand.\allowbreak{}lean:22\textendash{}30} & Reordering of the fourfold finite sum in Proposition~\ref{prop:2}. \\
\lean{pm\_\allowbreak{}pm} & \lean{ReSwapSumLe.\allowbreak{}lean:15\textendash{}16} & Products of slot permutations compose. \\
\lean{dot\_\allowbreak{}pm\_\allowbreak{}swap} & \lean{ReSwapSumLe.\allowbreak{}lean:18\textendash{}27} & A swap is self-adjoint (Proposition~\ref{prop:3}). \\
\lean{count\_\allowbreak{}rhs} & \lean{CountSame.\allowbreak{}lean:11\textendash{}20} & Summing by label, the last step of Proposition~\ref{prop:9}. \\
\lean{count\_\allowbreak{}same} & \lean{CountSame.\allowbreak{}lean:71\textendash{}88} & Each pair of distinct boxes in a column has one ordering with increasing label (Proposition~\ref{prop:9}). \\
\lean{isWH\_\allowbreak{}coeff\_\allowbreak{}one\_\allowbreak{}polynomial} (private) & \lean{CountCross.\allowbreak{}lean:13\textendash{}26} & A box with a match in a column has exactly one, so the inner sum on the right of Proposition~\ref{prop:7} equals \(N\). \\
\end{longtable}
}

{\small
\setlength{\LTpre}{8pt}\setlength{\LTpost}{8pt}
\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}L{.52\dimexpr\linewidth-12pt\relax}L{.48\dimexpr\linewidth-12pt\relax}@{}}
\caption{Lean locations for Section~\ref{sec:role}. The Lean writes \(a\)
for the rank, \(s\) for the twist and \(\mathrm{Fin}(q)\) for the slot set.
The locations in the second part were reported by an AI reviewer of
version 1.}\label{tab:application}\\
\toprule
\textbf{Statement} & \textbf{Lean location} \\
\midrule
\endfirsthead
\toprule
\textbf{Statement} & \textbf{Lean location} \\
\midrule
\endhead
\midrule
\endfoot
\bottomrule
\endlastfoot
The sole caller, \lean{clozelCohomological\_\allowbreak{}of\_\allowbreak{}three} & \lean{ClozelCohomologicalOfThree.\allowbreak{}lean:11} \\
The bound is passed to coefficient gluing, whose output is an algebraic coefficient representation with the required trace and Casimir comparisons and a nonzero cochain & \lean{ClozelCohomologicalOfRest.\allowbreak{}lean:19\textendash{}21}, \lean{IsStarRep.\allowbreak{}lean:102}, \lean{ClozelCohomologicalOf.\allowbreak{}lean:37\textendash{}49} \\
The application of Theorem~\ref{thm:A}: slots, columns, \(S\) the fiber of \(\tau\), \(f=Jv\); intertwining, isometry and the twist correction & \lean{CoefGlueHolds.\allowbreak{}lean:120\textendash{}150}, with the call at line 144 \\
The fiber of an embedding & \lean{KTypeData.\allowbreak{}lean:60} \\
The \(K\)-type construction supplies the slots and the tableau, with the embedding constant on each column and a formula for the label counts; the cochain construction carries the swap signs to the cochain values & \lean{KTypeHolds.\allowbreak{}lean:27}, \lean{KTypeData.\allowbreak{}lean:104\textendash{}111}, \lean{IsStarRep.\allowbreak{}lean:88\textendash{}93} \\
The Lie-action formula on the fiber (\lean{BigCx}) & \lean{IsStarRep.\allowbreak{}lean:75\textendash{}80} \\
The trace and Casimir scalar of the infinitesimal weights (\lean{CasVal}) & \lean{IsStarRep.\allowbreak{}lean:95\textendash{}98} \\
Shift identity \lean{cas\_\allowbreak{}shift}: the twist contributes \(-2t|S|+nt^2\) & \lean{SumFinVal.\allowbreak{}lean:33\textendash{}37} \\
Identity \lean{arith}: the corrected multiplicity sum is the Casimir scalar of the infinitesimal weights & \lean{SumFinVal.\allowbreak{}lean:111\textendash{}114} \\
The comparison \lean{IsSmall} with ceiling \(\kappa_\tau\) & \lean{ClozelCohomologicalOf.\allowbreak{}lean:37\textendash{}43} \\
The Kuga argument: Casimir difference, positivity, vanishing differential, cohomology & \lean{KgCasDiff.\allowbreak{}lean:37\textendash{}52}, \lean{KugaGlueHolds.\allowbreak{}lean:15\textendash{}21,80\textendash{}100}, \lean{KugaAbsHolds.\allowbreak{}lean:137\textendash{}181}, \lean{IsStarRep.\allowbreak{}lean:67\textendash{}70} \\
The assembled theorem on cohomological representations & \lean{ClozelCohomologicalOf.\allowbreak{}lean:55\textendash{}63}, \lean{ClozelCohomological.\allowbreak{}lean:8\textendash{}9}, \lean{ClozelCohomologicalModel.\allowbreak{}lean:10\textendash{}12} \\
\midrule
Sorting of the weights, the twist \(t\) and the monotonicity of \(\nu_\tau\) (\lean{sort\_\allowbreak{}data}) & \lean{PKTypeA.\allowbreak{}lean:207\textendash{}257} \\
The slots \((\tau,i,r)\) and the column code & \lean{PKTypeA.\allowbreak{}lean:13} and \lean{PKTypeA.\allowbreak{}lean:38} \\
The label count \(m_i=\nu_\tau(i)\) on the fiber of \(\tau\) & \lean{PKTypeA.\allowbreak{}lean:119} (\lean{cntQ}), \lean{CoefGlueHolds.\allowbreak{}lean:97\textendash{}101} \\
The added pairs \(r<i\) over one embedding from each conjugate pair & \lean{PKTypeA.\allowbreak{}lean:15} and \lean{PKTypeA.\allowbreak{}lean:259\textendash{}264} \\
The \(i\) extra occurrences of the label \(i\) & \lean{PKTypeA.\allowbreak{}lean:135\textendash{}182} \\
The eigenvalue \((u+t)^n\) & \lean{PKType.\allowbreak{}lean:26\textendash{}47} \\
The Hermitian tests for nonvanishing of the cochain & \lean{CochainExpansions/\allowbreak{}CochainHolds.\allowbreak{}lean:49\textendash{}105} \\
From a nonzero cochain to a nonzero scalar tensor & \lean{CoefGlueHolds.\allowbreak{}lean:63\textendash{}84} \\
A least-dimensional stable subspace satisfying the nonzero pairing
condition, and the matrix of its orthonormal basis & \lean{MatrixConjugateSums/\allowbreak{}Summand.\allowbreak{}lean:44\textendash{}56,79\textendash{}80} \\
\midrule
Complex cohomologicality, a consumer of \lean{clozelCohomological} &
  \lean{ModularityArgument/\allowbreak{}ClozelCohomology/\allowbreak{}ClozelCohC.\allowbreak{}lean:11,24} \\
Open-image literature input, a consumer of \lean{clozelCohomological} &
  \lean{TemperedProductOfSquareIntegrable.\allowbreak{}lean:277\textendash{}278} \\
Literature input \lean{clozel\_\allowbreak{}cohomological\_\allowbreak{}of\_\allowbreak{}literature}, a consumer of \lean{clozelCohomological} &
  \lean{EveryCharacterOfLiteratureOfVWin.\allowbreak{}lean:327\textendash{}328} \\
Cohomologicality and regular algebraic purity enter \lean{published\_\allowbreak{}results\_\allowbreak{}eigen} &
  Same file, lines 493\textendash{}494, 666\textendash{}667 and 689 \\
\lean{every\_\allowbreak{}character\_\allowbreak{}of\_\allowbreak{}literature\_\allowbreak{}of\_\allowbreak{}vWin} takes that package as an argument to the theta-integral result &
  Same file, lines 810\textendash{}811 \\
\lean{everyCharacter\_\allowbreak{}of\_\allowbreak{}row} and \lean{everyCharacter} &
  \lean{CharacterBoxes/\allowbreak{}MainConclusion.\allowbreak{}lean:7\textendash{}11} \\
\lean{allChi} and \lean{rhOfAll} &
  \lean{Supplements/\allowbreak{}Kernels/\allowbreak{}MainTheorems.\allowbreak{}lean:7\textendash{}9} \\
\lean{riemannHypothesis} uses \lean{rhOfAll} &
  \lean{Main.\allowbreak{}lean:4} \\
\end{longtable}
}

\section{How this document was produced}\label{sec:process}

\subsection{Version 1}

The automated run took place on 23 and 24 November 2026. Scripts built the
theorem's Lean import closure, extracted its dependency graph, produced a
plan from that graph and ran checks. The archive uses Lean 4.33.1. The source
module is
\path{Development/WeilBound/RepresentationTheoryGL/CasimirAlgebra/KugaCoordinates/CasimirBounds/CasBoundHolds.lean}.

Claude Opus 5.5 directed the process, selected the target, wrote the
instructions for the steps and reviewed the exposition. OpenAI models ran
through Codex. The build, the plan and the premise classification used
\texttt{gpt-6.1-terra}. The strategy pass and one of the two first reviews
used \texttt{gpt-6.2-astra}. The steps for proof-step extraction, related
work, drafting, the digest, literature search, scope, supplier tracing, the
classical proof structure, citation chasing, audit and revision used
\texttt{gpt-6.2-sol}, and so did the other first review. One of the two first
reviewers was therefore the model that drafted the text.

After the build and the premise classification, the drafting steps recorded
the reason for each proof step and compared it with the obvious
alternatives. They searched for related work and for precedents of
individual ideas, with write-ups of the archive's proof excluded from the
search. They drafted the exposition, traced the downstream uses of the
theorem and the Lean declarations that supply its hypotheses, added the
classical context, followed references in the sources found, and audited
quantifiers, necessity and signs.

The first revision applied 22 findings from the two first reviews and
rejected one after checking the evidence. A third review, by Claude Opus
5.5, led to three further edits; its other three findings had already been
addressed. A later audit led to one more correction, of a local
overstatement. Claude Sonnet 5.5 checked findings and ran the release check.
It found no mathematical error, matched all nine propositions to their Lean
lemmas and verified 12 hand computations. The citation check fetched about
50 citations and flagged 31 of them. The process corrected or narrowed 28
and removed three. The revision logs, the fix log and the citation check
that record these counts are in the folder \path{casbound/review-record} of
the release repository,
\url{https://github.com/lpkralv/alpoge-lean-expositions}.

\subsection{The review of version 1 and the changes in version 2}

On 27 November 2026, AI models completed seven reports on version 1.
Fable and Astra wrote the two adversarial verifications. A Claude Fable
5.2 model and an OpenAI Astra model wrote the two referee reports. Opus
and Sol each wrote a cold read, and Sol audited the prose. A Claude Opus
model consolidated the reports into 55 findings and checked disputed
facts against the sources. The revision log identifies Claude Fable 5.2
as the model that drafted version 2.

No reviewer found a mathematical error. Both verifiers recompiled the Lean
closure, and one of them matched every statement of version 1 to its Lean
declaration. The reports found
eight defects, all in citations, attribution or the description of the
process, and version 2 corrects them:
\begin{enumerate}
\item Version 1 said that the Lean community had certified ``the archive's
  statement and proof'' and cited only the archive and its remark. The
  certification is the joint statement \cite{JointStatement}, and it covers
  the Lean statement and proof of Mathlib's \lean{RiemannHypothesis}.
\item Version 1 labelled supplementary arguments ``checked by hand''. AI models checked
  those arguments. The label is now ``\notlean''.
\item Lists of citations had been attached to the last sentence of a
  paragraph, so that statements about the archive's proof appeared to cite
  unrelated literature. In one place version 1 said that the coordinate
  proof ``follows'' five classical sources. Each citation now accompanies
  the claim it supports.
\item Mathematics that is not in the Lean stood unmarked inside proofs tied
  to Lean lemmas. Supplementary results and blocks now carry a mark and
  are listed in
  Section~\ref{sec:limitations}.
\item Version 1 called its graders and first reviewers independent, although
  one of each was the model that drafted the text. The word is dropped.
\item The title of Rodgers's reconstruction \cite{Rodgers} was wrong for the
  version cited.
\item Reference \cite{AlpogeArchive} said that the archive links and
  checksums were on the home page. The accompanying remark gives the
  download locations \cite{AlpogeRemark}. Version 2 reports the part 01
  digest measured from a retained local copy.
\item A pinpoint citation for the isometry of normalized alternation named a
  section that does not state it. The reason is now given in
  Section~\ref{sec:hw}.
\end{enumerate}

The reviewers also asked for a reorganization, and version 2 makes it. The
statement and its classical meaning come first, the proof runs without
interruption, alternatives and counterexamples are in remarks and in
Section~\ref{sec:fail}, the application is in Section~\ref{sec:role}, and
Lean line references are in Section~\ref{sec:concordance}. Theorem~10 of version 1 is now Theorem~\ref{thm:A}. Propositions~\ref{prop:1}--\ref{prop:9} keep their
numbers. Version 1 used \emph{background} for the coefficient-module term. Theorem~\ref{thm:B}, the Observation, the running example and
Figure~\ref{fig:columns} are new in version 2. Propositions~\ref{prop:10}
and~\ref{prop:11} state as separate results the dominance comparison and the
transfer computation that version 1 had inside other proofs. The
abstract no longer reports the test of Section~\ref{sec:validation}. Two
physics papers, an unrefereed preprint and a historical paper that were
cited for standard facts have been removed from the references, together
with links to third-party copies. The statements and proofs of
Theorem~\ref{thm:A} and Propositions~\ref{prop:1}--\ref{prop:9} are
mathematically unchanged.

The draft drew on version 1, the consolidated findings, the Lean sources,
the version 1 citation log and the review reports.

\subsection{Review of version 2}

On 27 November 2026, Fable and Astra checked the revised mathematics and
its Lean concordance in two adversarial delta reviews. Codex Sol checked
specific sources, bibliographic data and provenance claims. The v1 citation
check and this targeted v2 check are the citation audits on record. On the resulting 25-page draft,
Fable and Astra separately recommended minor revision, Sol and Terra
each wrote a cold read, and Sol audited the prose. The reports cover the
draft before the final edits described in \texttt{ROUND2.md} and
\texttt{EDIT-LOG.md}.

\section{A test of the method on \texorpdfstring{\texttt{typePrimesN}}{typePrimesN}}\label{sec:validation}

The method was tested once, on another theorem of the same archive,
\lean{UpperTheory.\allowbreak{}T3.\allowbreak{}typePrimesN}, whose import closure has 1,194 lines. The
test concerns the pipeline. It is not evidence about the present text.

Jeremy Rodgers explains that theorem in Section~3.18 of his reconstruction
\cite[Section~3.18, pp.~57--59]{Rodgers}. The pipeline wrote its exposition
without access to write-ups of the proof. Its exclusions covered Rodgers's
work, \texttt{academia.edu}, \texttt{ulam.ai}, \texttt{hexagonmath.org} and
\texttt{alpo.ge}. A separate AI model extracted eight points from Rodgers
and other write-ups as an answer key, which the pipeline did not see. So the
test compares the exposition with an answer key that an AI model extracted
from published write-ups.

Two AI graders, \texttt{gpt-6.2-astra} and \texttt{gpt-6.2-sol}, graded the
exposition against the key, separately from each other. They were not
independent of the pipeline, since \texttt{gpt-6.2-sol} is also the model
that drafted the text. The graders ran on 24 November 2026, and some
pipeline steps were run again between rounds. Four grading rounds ran
before review. In the last round before review and in two earlier rounds
with retained grade reports, both graders recorded seven of eight points
captured and none wrong. After revision, both recorded eight of eight for
the exposition. The point missed before
the review was why the two primes need disjoint exceptional sets:
disjointness gives a usable local test in every residue characteristic. Both
reviews in that run raised the omission without seeing the key.

The release repository holds the exposition and the two grades made after
the revision, in the folder \path{validation-typeprimes}. The package of
version 1 did not include the grades made before the review.

The test covers one theorem. AI models chose the eight points, wrote the
exposition and graded it, and one of the graders was the drafting model. The
scores measure agreement between an exposition and eight points chosen by an
AI reader. They do not show that a mathematician can learn the argument from
the text.

\section{Limitations}\label{sec:limitations}

The recorded reviews and grading used AI
models, which may share blind spots. The model \texttt{gpt-6.2-sol} drafted
version 1, was one of its two first reviewers and one of the two graders of
Section~\ref{sec:validation}, and a Sol model wrote two of the seven reports
on version 1. The literature step of version 1 needed extensive correction,
and the review of version 1 still found the citation defects listed in
Section~\ref{sec:process}. The targeted source checks of version 2 included the theorem and its
callers.

The following material is supplementary to the Lean proof.
\begin{itemize}
\item The derivation of the label-free bound in the abstract and
  \eqref{eq:heights}, the Observation of Section~\ref{sec:boxes} and its
  partition interpretation, Figure~\ref{fig:columns}, the trace-form
  identification of \(K\), and the three comments after Theorem~\ref{thm:A}.
\item Theorem~\ref{thm:B}: the form by heights, the sum of squares, the
  equality case, and the pair-deficit identity \eqref{eq:pairdeficit}.
\item The running example.
\item In Section~\ref{sec:proof}: the explanation by the antisymmetrizing
  projector before Proposition~\ref{prop:3}, and every item headed Remarks,
  including the equality case and the spectrum of \(Y\) in
  Proposition~\ref{prop:3}, the reading of Proposition~\ref{prop:7} by
  heights, and the count by label after Proposition~\ref{prop:8}.
\item Section~\ref{sec:fail}: the comparisons with weaker estimates, the
  counterexample with a partly selected column and the variant with
  terminal subcolumns.
\item Section~\ref{sec:classical}: the realization by normalized
  alternation, the dominance comparison (Proposition~\ref{prop:10}), the
  highest-weight proof, sharpness and the equality statement, the transfer
  squares (Proposition~\ref{prop:11}) and their comparison with the pair
  deficit, and the content-formula route.
\end{itemize}
During production of version 1, an AI model
verified 12 hand computations. In the review of version 1, AI reviewers
rechecked the highest-weight proof, the transfer squares, the pair-deficit
identity, the projector formula, sharpness and the form by heights, algebraically
and numerically on small cases. The Fable referee proposed the global sum
of squares in Theorem~\ref{thm:B}(b). The pair-deficit identity already
appeared in version 1. One reviewer checked the global identity numerically
in 13 configurations, and the consolidating model checked it algebraically.
One reviewer checked the
variant with terminal subcolumns in 74 two-column cases, and another argued
it algebraically. Statements written for version 2 that follow from these by
short arguments include the Observation, Theorem~\ref{thm:B}(c), the
equality statement of Section~\ref{sec:hw}, the numbers in
Figure~\ref{fig:columns} and the two-dimensional running-example calculations. The
version 2 delta reviews checked these before the final edit round. The
draft reviewed by the referees contained only the two-dimensional example.

The supplied Lean archive has no licence file. This document cites the
archive and gives the theorem in mathematical notation, with identifiers for
locating the formal results. Reports of errors can go to
\url{https://github.com/lpkralv/alpoge-lean-expositions} or
\href{mailto:lpslot@me.com}{lpslot@me.com}.

\end{document}